\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={Exact Minimax Time Exponents for Nonsmooth Absolute Nash Value Regret in One-Point Dynamic Zero-Sum Games},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\KL}{KL}
\newcommand{\RR}{\mathbb R}
\newcommand{\EE}{\mathbb E}
\newcommand{\cR}{\mathcal R}
\newcommand{\arch}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\pmlr}[3]{\href{https://proceedings.mlr.press/v#1/#2.html}{PMLR #1, #3}}

\title{Exact Minimax Time Exponents for Nonsmooth Absolute Nash Value Regret in One-Point Dynamic Zero-Sum Games}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 31, 2026}

\begin{document}
\maketitle

\begin{abstract}
For fixed joint dimension $D$, the minimax expected absolute Nash
value regret against non-anticipating adversaries is of order
$T^{1-a}(\log(eT))^a$, where $a=2/(D+6)$. A controller chooses both
actions in a changing zero-sum game and observes one exact payment
per round. Regret is the absolute difference between total payment
and the value of the sum of the realized games. We extend the smooth
upper bound on balls to $[0,1]$-valued convex--concave payoffs on
products of full-dimensional compact convex bodies, allowing boundary
jumps and retaining polynomial dimension factors. Our anytime policy
orients boxes using past payments. Local section volume controls
both sampling cost and the interpolation error that persists after
refinement. Even for smooth games, one adaptive choice of
continuation forces the logarithm. An oblivious adversary forces
the same power of $T$. With independent private coins, cooperating
players who see only their own actions and the common payment
incur linear worst-case error even with at most one saddle change
within a fixed positive path budget. One fresh shared uniform draw
per round restores the joint rate. For the sum of stage values on
balls, independent players given the horizon, radius and path budget
attain the minimax time and path exponents up to logarithms.
\end{abstract}

\section{Introduction}\label{sec:intro}

A row player pays $(1+x)/2$ for $n$ rounds and $(1-x)/2$ for
the next $n$, where $x\in[-1,1]$ and the column has no effect.
By switching from $-1$ to $1$ halfway through, the row can pay
zero throughout. Yet every fixed row pays exactly $n$. The sum
of the stage values is therefore zero, whereas the value of the
sum is $n$.

Now let the second half repeat the first. The two sequences agree
through round $n$ and have the same stage values throughout. This
time one fixed row attains every stage minimum, so the aggregate
value falls from $n$ to zero. Even a complete list of stage values
cannot tell us the value of the sum.

In general, a continuation can make the aggregate value depend on
earlier payoffs near any one of many action pairs. By the time a
controller learns which pair matters, it can no longer query those
payoffs. How much of the past can it learn from one payment per
round?

On two intervals a joint controller can attain expected absolute
error of order $T^{3/4}(\log(eT))^{1/4}$. To see where the logarithm
comes from, imagine hiding a bit in each of many disjoint regions
of the action space during the first half. A continuation fixed
in advance can test one particular bit. An adversary who observes
play can look for a bit the controller would get wrong, even
allowing for what it might learn from the continuation itself.
For the smooth family used in our lower bound, we can isolate the
cost of this choice. When the regions are announced, fixing the
continuation in advance removes the logarithm on that family
(Section~\ref{sec:announced}).

\subsection{Timing, information and values}\label{sec:model}

Let $p,q\ge1$, $D=p+q$, and $K=K_1\times K_2$ for known full-dimensional
compact convex bodies in $\RR^p,\RR^q$. Write $B_d$ for the closed
Euclidean unit ball, $|u|$ for Euclidean norm and $|E|$ for volume.
On round $t$ a Borel field $f_t:K\to[0,1]$ is convex in the minimizing
row $x$ and concave in the maximizing column $y$. The joint controller
chooses $(X_t,Y_t)$ and observes only $f_t(X_t,Y_t)$, the exact
payment at the played pair.

A non-anticipating adversary may know the policy and all past
fields, action pairs, payments and draws. It commits to $f_t$
before the controller makes its fresh draws, which are independent
of the pre-play information. Histories and policy states are
standard Borel. Policies are measurable and may use tapes of
independent uniform random variables. The field is jointly
measurable in the pre-play information and its arguments. We write
$\EE_t$ for conditional expectation given this information, including
$f_t$. An oblivious adversary fixes the entire sequence before play.
In either case we evaluate alternative actions on the fields
realized along the actual history.

For a bounded convex--concave field $F$ write
$v(F)=\inf_{x\in K_1}\sup_{y\in K_2}F(x,y)$. Define
\[
 S_t=\sum_{i\le t} f_i(X_i,Y_i),\qquad
 V_t=v\Big(\sum_{i\le t}f_i\Big),\qquad W_t^{\mathrm{st}}=\sum_{i\le t}v(f_i).
\]
Our main loss is $N_T=|S_T-V_T|$. Taking the absolute value
before averaging rules out cancellation between overpayment and
underpayment. Even a constant sequence illustrates the difference.
In the game $(1+xy)/2$ on $[-1,1]^2$, let the row play $x=1$ and
the column repeat a single fair sign. Then $S_T$ is equally likely
to be zero or $T$, while $V_T=T/2$. Hence $|\EE(S_T-V_T)|=0$ and
$\EE N_T=T/2$.

The value is monotone, commutes with addition of constants and is
$1$-Lipschitz in supremum norm. Consequently $S_t$, $V_t$ and
$W_t^{\mathrm{st}}$ start at zero and have increments in $[0,1]$.

Even when the game has no saddle, reversing the minimax order
gives the same value. Section~\ref{sec:inward} proves this and
measurability by approaching the boundary from the interior.

\subsection{Three guarantees}

We write $\cR_{\mathrm{ad}}$ and $\cR_{\mathrm{ob}}$ for the
minimax risk $\inf_\pi\sup_f\EE_\pi N_T$ of a joint controller
against non-anticipating and oblivious adversaries, respectively.
Let
\[
 a=\frac{2}{D+6},\qquad \rho=1-a,\qquad
 \Lambda(T)=\lceil\log_2(2T)\rceil,\qquad
 R_T=T^\rho\Lambda(T)^a .
\]
Other logarithms are natural. Constants denoted by $c_*,C_*$ below
are positive numerical constants and may vary between bounds.

\begin{theorem}[Aggregate value]\label{thm:main}
For every positive integer $T$ and every such product,
\begin{align*}
 c(D)R_T &\le \cR_{\mathrm{ad}}\le \min\{T,C(D)R_T\},\\
 c(D)T^\rho &\le \cR_{\mathrm{ob}}\le\cR_{\mathrm{ad}}.
\end{align*}
One can take $c(D)=c_*D^{-17}$ on general bodies and $c_*$ on unit balls.
An anytime policy attains the upper bound at every deterministic horizon
with $C(D)\le C_*D^{147}$. Given separate John normalizations and exact
membership oracles, its per-round cost is polynomial in time and dimension
in real arithmetic with comparisons, square roots, logarithms, exponentials
and uniform real draws. Both lower bounds hold for twice continuously
differentiable fields with $1$-Lipschitz values and gradients in normalized
coordinates. The adaptive test uses just one choice of suffix after
observing the prefix action pairs and payments.
\end{theorem}

For fixed $D$ the first line determines both exponents. It gives
$T^{3/4}\Lambda(T)^{1/4}$ on two intervals, where $p=q=1$. The
earlier upper bound for general bounded games on balls had time
exponent $1-1/(D+3)$~\cite[Theorem~3]{wp}, or $4/5$ on two
intervals. We attain the smooth rate on arbitrary bodies. The
second line leaves open whether an oblivious adversary can force
the logarithm. The operation count in Section~\ref{sec:complexity}
gives no bit-complexity bound.

\begin{remark}[A smaller dimension factor]
If the horizon is known, the minimax upper bound holds with
$C_*(D+1)^{32}$ in place of $C_*D^{147}$. The saving comes from
counting large normal slopes together with the locations where
they can occur. A cover of the boundary of a parallel body then
determines a family of quadratic regularizers. At each regularized
saddle it suffices to test two slices. Appendix~\ref{sec:quadratic}
combines the estimates of Section~\ref{sec:probes} with finite
minimax to prove existence without a polynomial operation bound.
\end{remark}

Can two players match the joint controller if they agree on a
policy before play? In the private model each knows the clock,
its own actions and draws, and the common payment. The players
cannot exchange messages, observe opposing actions or share private
coins. Their tapes are independent, also conditionally on any
advance public signal visible to the adversary. We allow full
cooperation subject to these restrictions.

\begin{theorem}[Private play and incentives]\label{thm:private}
Put $n=\lfloor T/2\rfloor$. Even for cooperating private players the
worst expected $N_T$ is at least $n/4$ against an adversary observing
only past payments. The private minimax order is $\Theta(T)$.
One common uniform draw per round, hidden until the field is fixed,
suffices to implement the anytime joint bound.

Separately, even with arbitrary coordination, a bound $R$ on one
side's expected external regret on each of two specified oblivious
sequences forces expected $N_T$ at least $n/2-R$ on one of them.
\end{theorem}

With the same private observations, the players can track the
sum of the stage values when the saddles move slowly. We measure
motion in the original coordinates. Suppose each body has diameter
at most one and contains a ball of radius $r>0$. Given a budget
$P\ge0$, we assume that the realized sequence admits saddle pairs
$z_t^*=(x_t^*,y_t^*)$ satisfying
\[
 P_T=\sum_{t=2}^T\big(|x_t^*-x_{t-1}^*|+|y_t^*-y_{t-1}^*|\big)\le P .
\]
The promise requires only that such a path of attained saddles
exist almost surely. The players need never observe it. Write
$L_T(P,r)=
\sqrt T+T^{2/3}(P/r)^{1/3}$.

\begin{theorem}[Dynamic values]\label{thm:dynamic}
Given $T,P,r$, two uncoupled players with independent randomness,
each using only its own domain, actions and scalar payoffs, can guarantee
\[
 \EE|S_T-W_T^{\mathrm{st}}|
 \le\min\{T,C_*(D+1)^{32}\log(eT)\,L_T(P,r)\}
\]
against non-anticipating games with $P_T\le P$. Already on balls of
radius $r\le1/2$, for every joint controller some deterministic oblivious
sequence under this promise gives
\[
 \EE|S_T-W_T^{\mathrm{st}}|\ge c_*\min\{T,L_T(P,r)\}.
\]
\end{theorem}

The opening example admits a saddle path with just one change.
We can impose the same restriction on the games that give the
aggregate lower bounds, at a cost that depends on the path budget.

\begin{corollary}[One saddle change]\label{cor:switch}
Under the same diameter convention, restrict the joint aggregate
problem to games admitting a saddle path of length at most $P$
with at most one change. With $\alpha=\min\{1,P\}$ its adaptive and
oblivious minimax risks are at least, respectively,
\[
 c_*(D+1)^{-8}\alpha^4 R_T
 \quad\text{and}\quad c_*(D+1)^{-8}\alpha^4 T^\rho .
\]
With a common saddle $V_T=W_T^{\mathrm{st}}$ and the zero-budget
guarantee of Theorem~\ref{thm:dynamic} applies to both.
\end{corollary}

For fixed $D,r$ and fixed $P>0$, Theorem~\ref{thm:dynamic}
gives time exponent $2/3$ for $W_T^{\mathrm{st}}$.
By Corollary~\ref{cor:switch}, even if all the motion occurs
at a single time, a joint controller still faces the aggregate
exponent $\rho\ge3/4$. For private players on balls, an adversary
observing only past payments can force aggregate error of order
$T\min\{1,P/r\}$ with just one change
(Section~\ref{sec:privatemotion}).

The proofs also give sharper dependence on dimension and on the
path budget. Section~\ref{sec:lower} obtains the coefficient
$c_*D^{-4}$ for both aggregate lower bounds on general bodies.
Finer observation bins reduce the dimension factors to order
$(D+1)^9$ for dynamic values in Section~\ref{sec:path} and
$(D+1)^8$ for the known-horizon aggregate bound in
Appendix~\ref{sec:quadratic}. For bounded games,
Section~\ref{sec:switch} replaces $\alpha^4$ by $\alpha^2$.

\subsection{Overview of the proofs}

The controller in Theorem~\ref{thm:main} must learn the cumulative
game while keeping its payments close to the value of that game.
A play chosen solely to measure a payoff can cost a full unit
of regret. To keep the number of such plays small, we interpolate
between measurements.

Near a crease, a uniform grid fine enough to resolve the kink wastes
samples in directions parallel to it. We use a table of the
cumulative game to orient boxes along directions in which the game
is nearly affine. The difficulty is that the boxes change. A new
box may suit the next round, but we cannot resample an earlier
payoff at its corners.

At each point we consider the displacements for which the
midpoint defect of the smoothed cumulative game does not exceed
a threshold. They form a symmetric section. With the threshold
held fixed, a large new defect uses up some of the slack on a
substantial fraction of the section. We integrate the remaining
slack over the section and use the decrease in this integral to
bound the accumulated error. A second estimate limits the volume
of the region where sections are small, and hence the number of
boxes we need.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\hline
Section & Quantities & Role in the aggregate upper bound \\
\hline
\ref{sec:inward} & $F_j,E,A(z)/n_z$ &
  Relate table accuracy to the inward slopes in \eqref{eq:accuracy}. \\
\ref{sec:sections} & $K_z,V(z)$ &
  Control reciprocal section volumes by \eqref{eq:volume}. \\
\ref{sec:cover} & $\psi(V),J_i,M_i$ &
  Bound cumulative bias and sampling cost in \eqref{eq:bias} and \eqref{eq:cap}. \\
\ref{sec:play} & $H,h$ &
  Control payments under the sampling budget \eqref{eq:budget}. \\
\hline
\end{tabular*}
\end{center}

The exponent follows by comparing the variance of a table entry
with the accuracy it needs. For a table covering $H$ rounds at
bandwidth $h$, the weighted number of sampling locations on any
one round is at most
$M=R_0^D h^{-D/2}$, where $R_0$ depends only on dimension. The
table receives a measurement with probability $h$ on each active
round. At a grid point with depth index $n_z$, the normalized
sampling error has variance at most $4M/(Hh n_z^2)$. Dividing by
the squared tolerance at scale $h/n_z$ cancels the depth factors.
A factor $\Lambda(H)$ in \eqref{eq:budget} suffices to control
all entries at every prefix. Thus for fixed $D$ and large $H$,
the finest feasible bandwidth satisfies
\[
 Hh\asymp_D h^{-D/2}h^{-2}\Lambda(H),
 \qquad Hh\asymp_D H^\rho\Lambda(H)^a .
\]
Measurements cost at most $Hh$ in expectation. On the remaining
rounds the controller uses the table to correct the discrepancy.
If it has paid too much, it fixes a column that protects the
prefix value and learns a row against that column. If it has paid
too little, it exchanges the roles. Each change of sign in the
estimated discrepancy starts a new interval. Only the last
interval in an epoch enters the error bound.

The lower bound in Section~\ref{sec:lower} explains why the
controller needs simultaneous accuracy. We place bumps with heights
of order $h$ in disjoint balls with radii of order $\sqrt h$.
There is room for at least $c_D h^{-D/2}$ balls, each hiding one
bit. If the adversary ends the game with constant fields, each
visit to a ball costs a constant in expectation, yet contributes
only $O(h^2)$ relative entropy about its bit. A different
continuation can make any one of these bits decisive.

For each possible continuation, consider the controller's expected
total payment conditional on the observed prefix. Each prediction
gives a guess for the corresponding bit and already allows for
what the controller might learn from that continuation. The
adversary knows the bits, so if any guess is wrong it can select
the corresponding continuation. The extra logarithm is the cost
of recovering the whole vector of bits.

For private play, Section~\ref{sec:private} proves the lower bound
in Theorem~\ref{thm:private} by coupling two games with identical
payments and different aggregate values. For Theorem~\ref{thm:dynamic}
the difficulty is that the comparator path may be chosen after
play. Lemmas~\ref{lem:drop} and~\ref{lem:feedback} in
Section~\ref{sec:probes} turn a drop in a convex minimum into a
detectable payment difference and allow the choice of comparator
in hindsight. Section~\ref{sec:path} applies these estimates to
paths and proves the matching lower powers on balls.
Section~\ref{sec:switch} limits the motion of the saddle in the
aggregate test to prove Corollary~\ref{cor:switch}.
Section~\ref{sec:verification} describes the finite checks.

\subsection{Related work}

For the aggregate value on balls, Wu and Peng~\cite[Theorem~3]{wp}
obtained the smooth upper rate $R_T$ and an oblivious lower bound
of order $T^\rho$. For bounded convex--concave games their upper
bound was of order $T^{1-1/(D+3)}(\log(eT))^{1/(D+3)}$. We adapt
their smooth test and their argument for the last interval, giving
both proofs below.

The nonsmooth power $\rho$ on balls can already be obtained by
combining entropy comparisons at prescribed means with oriented boxes,
at the cost of a larger logarithmic exponent $1+2(D+2)/(D+6)$.
Weighting the boxes by volume reduces this exponent to $a$ and gives
polynomial dimension factors uniformly over shapes. For the matching
lower bound we allow the adversary to choose the continuation after
observing the prefix.

Comparisons across game models depend on the loss and on what a
player observes. In changing matrix games, Rivera Cardoso, Abernethy,
Wang and Xu~\cite[Theorem~5]{cardoso} bound $|\EE(S_T-V_T)|$
using feedback from the sampled entry. The fair-sign example in
Section~\ref{sec:model} separates this loss from $\EE N_T$.
See also Rivera Cardoso, Wang and Xu~\cite{rcwx} for saddle-point
regret and matrix feedback. Roy et al.~\cite[Definition~3.1 and
Theorem~3.1]{roy} put the absolute value inside the expectation
as we do. Their unconstrained extragradient bound assumes
smoothness and curvature. The zeroth-order choice in their
equation~(21) uses $O((p+q)T^{5/2})$ stochastic oracle calls
for an $O((1+\sigma)T^{3/4})$ bound at noise level $\sigma$.
Zhang et al.~\cite[Theorem~6]{zhang} study the sum of stage values
in time-varying matrix games with gradient feedback.

For dynamic regret, Liu et al.~\cite[Corollary~2]{liu} obtain
the $T^{2/3}P^{1/3}$ term up to logarithms and geometric factors
for one-point convex optimization under a Lipschitz assumption.
Wu and Peng~\cite[Theorems~1 and~2]{wp} give the time and path
powers on balls for convex losses and for a two-comparator gap.
That gap compares the two best responses to the realized opposing
actions and can be negative.

The stage-value powers on balls already follow from their
single-player guarantee for the positive part of regret. Run two
independent copies, rescale each path budget by the ball radius
and apply the saddle inequalities. Their upper bound carries a
factor $\log^{20}(eDT)$ and has finer dimension dependence.
Section~\ref{sec:path} gives a direct argument on general bodies
with a single logarithm. Section~\ref{sec:adapt} quantifies the
cost of adapting to a common saddle on balls.

The single-point smoothing argument goes back to Flaxman, Kalai
and McMahan~\cite{fkm}. Our exploration uses the geometry of convex
functions, as in multiscale exploration~\cite{be}, kernel
methods~\cite{bel} and exploratory distributions~\cite{lat}.
Related one-point methods include online Newton updates~\cite{newton},
Gaussian exploration~\cite{bak} and the general-body algorithms of
He and Zhang~\cite{hz}. These methods compare cumulative convex
loss to a fixed action. In our setting a single measurement updates
an entire interpolant by inverse probability weighting. The update
is conditionally unbiased for the interpolant, whose error relative
to the true game must be bounded separately. On exploitation rounds
the same feedback supplies a gradient estimate. In
EXP3-IX~\cite{neu}, implicit exploration offsets the sampling
denominator in a finite-arm estimator.
Gao and Gao~\cite[Theorem~1.1 and Section~4]{gao} obtain order
$\sqrt{T\log(2T)}$ for expected signed regret on an interval,
with an oblivious quadratic lower bound. They distinguish
two information sets when a comparator depends on future play.
Our lower bound instead asks how much information the controller
can retain about many regions at once. As in noisy query
problems~\cite{gu}, the transcript updates the odds of individual
bits. Here the adversary must also turn a decoding error into a
value discrepancy using a single admissible continuation.

The proof of Rivera Cardoso et al.~\cite[Theorem~1 and supplement]{cardoso}
already implies an obstruction involving just one player's external
regret. Section~\ref{sec:incentive} derives the constant from that
proof and doubles it by using opposite continuations. Vyas and
Bullins~\cite[Theorems~4.5 and C.3]{vyas} also study incompatibility
under curvature assumptions. Even if both players forgo their
external-regret guarantees and cooperate, they still face a problem
of communication. In a fixed unknown matrix game, players can signal
through actions even with noisy payoffs and no shared seed, as
Moustakas~\cite[Theorem~1]{mou} shows for last-iterate convergence.
A changing game can reproduce those signals while changing the
aggregate value. Decentralized Nash-gap bounds for discounted
Markov games, such as those of Etesami~\cite[Theorem~13]{ete},
concern a different objective.

\subsection{Why the boxes must adapt}\label{sec:crease}

A single crease illustrates the cost of an isotropic grid. For
$f(x,y)=1/2+|x_1-1/3|/4$ on $[0,1]^D$, the crease cuts $s^{1-D}$
dyadic cubes of side $s$. Along an edge that crosses the crease,
$1/3$ lies a third of the way in from one endpoint. The chord thus
exceeds the midpoint value by $s/12$. Counting just one such edge
per cube, with multiplicity, gives a total defect of $s^{2-D}/12$.
In two dimensions this sum stays bounded as the mesh shrinks,
which explains why a quadtree works in Appendix~\ref{sec:tree}.
In higher dimensions the number of cubes along the crease grows
too quickly. Each records the same variation in a single direction.

Long boxes parallel to the crease would avoid this repetition.
The controller must infer their directions from past payments,
knowing that later refinements can do nothing about errors already
incurred. To decide how large these errors may be, we first ask
how accurately the table must approximate the game for one action
to protect its value against every opponent.

\section{Inward comparisons and local precision}\label{sec:inward}

The crease in Section~\ref{sec:crease} calls for different
resolutions in different directions. Even along a single line,
the accuracy we need varies from point to point. A convex slice
on $[-1,1]$ can stay zero up to $1-\epsilon$ and then rise linearly
to one. Where the slope is steepest, a small move inward gives
the largest gain. We use this gain to absorb the error in the
table. The difficulty is to choose the move before we know the
opponent's action.

\subsection{Values at the boundary}

Boundary jumps can prevent attainment of a saddle. To see why the
two minimax orders still agree, translate an interior point of each
body to zero and restrict both domains to their $(1-\epsilon)$ dilates.
Slice secant bounds give joint continuity on this compact interior
product, so the restricted game has a saddle by minimax~\cite{sion}.
For $0\le F\le b$, contracting the row
increases its cost by at most $b\epsilon$ and contracting the column
decreases its return by at most $b\epsilon$. Thus the full upper value
is at most the restricted value plus $b\epsilon$, and the full lower value
at least the restricted value minus $b\epsilon$. Taking $\epsilon$ to
zero gives equality, also for signed bounded games by translation.
For measurability, inward contraction and interior continuity allow
each slice supremum to be taken over a countable dense subset of the
interior. The same argument applies to the infimum of the resulting
bounded convex function.

\subsection{Normalization and parameters}

Separate invertible affine changes preserve all observations, values
and strategy comparisons. John's ellipsoid theorem~\cite{john} lets
us arrange $B_d\subset K_j\subset dB_d$ on each side (outer radius $\sqrt d$ for
symmetric bodies centered at zero). In particular each outer radius
is at most $D$. For the Minkowski functional $\gamma_j$ of $K_j$ put
\[
 t(z)=1-\max\{\gamma_1(x),\gamma_2(y)\},\qquad z=(x,y).
\]
This concave depth is $1$-Lipschitz in Euclidean distance, by
subadditivity and the two included balls. A point of depth $t$ has
Euclidean margin at least $t$. The polar gauge is the support function
$\gamma_{K_j^\circ}(u)=\sup_{b\in K_j} b\cdot u$. At an interior point
of any convex slice of range at most one, every subgradient satisfies
\[
 x\cdot u\ge\gamma_{K_j^\circ}(u)-1\ge |u|-1 .
\]
The support inequality at each $b$ gives the first bound and the
included ball gives the second. For the column we apply the same
argument to the negative slice. A gauge here need not be even.

We first construct a table for a horizon $H$. To use several
such tables in the anytime policy, we allow a table to omit an
initial segment by replacing its fields with zero.

Three choices among the following dimension-dependent constants
explain the scales in the proof. The kernel power $L$ makes the
contributions of thin boundary layers summable. We choose $\zeta$
and $\eta$ so that moving inward at scale $\zeta h$ compensates for
table errors at the smaller scale $\eta h$ in the interior. The
remaining constants account for the losses in recovering the
sections and sampling their covers.
\begin{equation}\label{eq:parameters}
 \begin{aligned}
 L&=128D, & \zeta &=(2^{12}D^2L)^{-1},\\
 \eta&=2^{-16}\zeta,& \beta&=\eta/(2^{12}D),\\
 k&=1/64,&\delta&=k^3/(16D),\\
 Q&=128D/\beta,&B_0&=32D Q(D/\delta)^2,\\
 C&=2^{10}D^2/\beta,&\ell&=1/(1024 C),\\
 U_0&=2^{16}DC,&G_0&=2L B_0+4D^2,\\
 c_0&=\eta\ell^6/(2^{48}D^2 U_0^2),&R_0&=2^{16}G_0/c_0,\\
 P_D&=2^{14}\eta^{-2}R_0,&C(D)&=2^{20}(D+6)^2 L P_D^2 .
 \end{aligned}
\end{equation}
In particular, $Q$ bounds the tilts in the proof of
Lemma~\ref{lem:volume}, and $R_0$ enters the packing bound
\eqref{eq:cap}. Both affect the bandwidth through $P_D$ in
Section~\ref{sec:play}.

\subsection{Compactly supported smoothing}

We smooth each field at a bandwidth
$h=4^{-m}\le1/[256(D+6)]$, with $m$ a positive integer and $Hh\ge D$.
Set $b=8Dh$. To distinguish the thin layers near the boundary, for
$t>0$ let $n(t)$ be the least power of two at least one with
$n(t)^{-L}\le t$. Write $n_z=n(t(z))$ and $N=n(b/2)$.
We compare strategies on $\Omega=(1-b)K$. Interpolation and
changes of center require some room beyond this set, so we also use
\[
 P=(1-b+\beta h/N)K,\qquad
 P_{1/2}=(1-b+\beta h/(2N))K.
\]
Here $P$ denotes a domain. It will again denote a path budget
in Section~\ref{sec:path}. On $P$ one has $n_z\le N$. On $P_{1/2}$ the
margin inside $P$ is at least $t_0=\beta h/(4n_z)$. Indeed, if
$t(z)\le 2b$, then $N\le2n_z$ since $2^L\ge4$. Otherwise the
margin is at least $t(z)-b>b$.
Also, if $z\pm e\in P$ and $0\le s\le1/2$, concavity of depth at
$z$ and along each segment gives
\[
 (1-s)t(z)\le t(z\pm se)\le(1+s)t(z).
\]
Thus these points have indices between $n_z/2$ and $2n_z$.

The perturbation $U$ has independent coordinates $U_j$ of density
\[
 \frac{L}{2h}(1-|u|/h)_+^{L-1}.
\]
Define $g_i(z)={\mathbb E}_U f_i(z+U)$,
$F_j=H^{-1}\sum_{i\le j}g_i$, and for any such prefix $F$ put
\[
 A(z)=h(4+x\cdot F_x(z)-y\cdot F_y(z)).
\]
Here subscripts $x,y$ denote gradients. Dividing by $H$ keeps
each prefix in $[0,1]$ and gives every new summand the same
normalization. In an omitted initial segment we take $g_i=0$.
Every sampled argument on $P$ lies in the interior because
$|U|\le Dh$ and $t(z)\ge b/2$. At margin $d$, secants bound the
slope of each slice by $1/d$. The fields are thus jointly locally
Lipschitz in the interior. Convolution gives continuous derivatives
by averaging the almost everywhere gradients, as one can also see
by integrating on coordinate lines and translating the continuous
kernel. Convexity and concavity persist on a neighborhood of $P$.

Near the boundary smoothing may give a poor pointwise
approximation. For the value, however, the cost of smoothing is
small. Writing $v_\Omega$ for the value on $\Omega$, we have in
the absence of omissions
\begin{equation}\label{eq:transfer}
 |H v_\Omega(F_j)-V_j|\le bj .
\end{equation}
Indeed, for $x\in(1-b)K_1$ and $y\in K_2$, independence allows
Jensen's inequality in the row before applying concavity to
$(1-b)y+U_y=(1-b)y+b(U_y/b)$ in the column. Since $U_y/b\in K_2$,
this gives $g_i(x,(1-b)y)\ge f_i(x,y)-b$. For $x\in K_1$ and
$y\in(1-b)K_2$ the reverse estimate is
$g_i((1-b)x,y)\le f_i(x,y)+b$. Summing each inequality before
taking extrema proves \eqref{eq:transfer}. Deleting an initial
segment costs at most its length in addition.

\subsection{Stability of the local scale}

The radial derivatives in $A$ control even the tangential component
of each gradient. More precisely, on $P$,
\begin{equation}\label{eq:slopes}
 2h\le A(z),\qquad |F_x|+|F_y|\le2A(z)/h,\qquad
 A(z)/h\le4+4D/t(z).
\end{equation}
To see this, let $u,v$ be the two gradients of the normalized
unsmoothed prefix at the integration point $w$. In the average
defining $A(z)/h$, the integrand $I_z(w)=4+x\cdot u-y\cdot v$
is at least $2+(1-Dh)(|u|+|v|)$ by the polar inequalities and
$|w-z|\le Dh$. Each slope is at most $2/t(z)$ throughout the
support. Averaging proves \eqref{eq:slopes}.

The table gives us values from which to estimate $A$ by short
secants. We therefore need to know how much the scale can change
along a secant. For $z,z'\in P$,
\begin{equation}\label{eq:local}
 |z-z'|\le 4D\zeta h/n_z\quad\Longrightarrow\quad
 1/8\le A(z')/A(z)\le8,\qquad n_z/2\le n_{z'}\le2n_z .
\end{equation}
The distance condition and the Lipschitz bound for depth put the
depths within a factor of two. To compare the two averages, first
discard under either law the event that a normalized noise coordinate
lies within $1/(8n_z)$ of the edge of $[-1,1]$. Its mass is at most
$D(8n_z)^{-L}$, so it contributes at most
$D(8n_z)^{-L}(4+8D/t(z))\le1$ to that average.

For each direction of comparison we discard only the edge
of the law on the left. On what remains, the other density
is positive. As the center moves between $z$ and $z'$,
each normalized edge distance stays above $1/(16n_z)$. The change
in log density is therefore at most $64LD^2\zeta<1/2$. At common
arguments $|I_z-I_{z'}|\le 4|z-z'|/t(z)\le1$. Each average is thus
at most twice the other plus three, and both are at least two.
This proves \eqref{eq:local}. The power $L$ lets the comparison
radius shrink slowly even when the distance to the boundary is small.

\subsection{From local accuracy to a strategy}

When choosing directions for interpolation, we can estimate
$A$ separately at each point. When choosing a row, we need a
single action that works against every column, and conversely.
The same accuracy suffices for both purposes. We require the
finite table, extended to $P$ as a function $E$, to satisfy
\begin{equation}\label{eq:accuracy}
 |E(z)-F(z)|\le\eta A(z)/n_z .
\end{equation}
For the pointwise estimate we can adapt the length of the secant
to the test point. Put $s=\zeta /n_z$ and define
\[
 \widehat A(z)=4h+
 \frac{E(x,(1-sh)y)-E((1-sh)x,y)}s .
\]
With $F$ in place of $E$, the supporting inequalities at $z$
bound the numerator above by $s(A(z)-4h)$. At $z'=(1-sh)z$ the
same inequalities bound it below by $s(A(z')-4h)/(1-sh)$.
By \eqref{eq:slopes}--\eqref{eq:local} the exact proxy lies between
$A(z)/16$ and $A(z)$, since $(1/8-2sh)/(1-sh)\ge1/16$.
At the two evaluation points, \eqref{eq:accuracy} and
\eqref{eq:local} bound the total error after division by $s$ by
$32\eta A(z)/\zeta$. Thus
\begin{equation}\label{eq:proxy}
 A(z)/32\le\widehat A(z)\le2A(z).
\end{equation}

For the choice of action, the joint index $n_z$ is unavailable
because it depends on both players' actions. We use a uniform
contraction, setting $x^-=(1-\zeta h)x$, $y^-=(1-\zeta h)y$
with the same $\zeta$ everywhere. On $\Omega$,
\begin{equation}\label{eq:cross}
 E(x^-,y)\le F(x,y^-)+8\zeta h,\qquad
 E(x,y^-)\ge F(x^-,y)-8\zeta h .
\end{equation}
The two evaluation points are joined by the path
$w(u)=(e^u x^-,e^{-u}y)$ for $0\le u\le l=-\log(1-\zeta h)$.
It lies in $\Omega$, has speed at most $2D$ and satisfies
\[
 F(x,y^-)-F(x^-,y)=\int_0^l A(w(u))/h\,du-4l .
\]
At either endpoint $w$, the adjacent segment of parameter length
$\zeta h/n_w$ contributes at least $\zeta A(w)/(8n_w)$ to the
positive integral by \eqref{eq:local}. This covers the error
$\eta A(w)/n_w$ at that endpoint. Each inequality in \eqref{eq:cross}
uses just one endpoint, so the segments may overlap. Since
$l\le2\zeta h$, the term $4l$ costs at most $8\zeta h$.

The extension takes the value at a nearest grid point separately
on each side, with the grid contained in $\Omega$. Although $E$ need
not be convex--concave, both pure orders
\[
 \underline v(E)=\max_y\min_x E(x,y),\qquad
 \overline v(E)=\min_x\max_y E(x,y)
\]
on $\Omega$ are attained and computable by enumeration. First transfer
a saddle $(x_*,y_*)$ of $F$ on $\Omega$ to $E$ by \eqref{eq:cross}.
The column $y_*^-$ guarantees at least $v_\Omega(F)-8\zeta h$, and
$x_*^-$ guarantees at most $v_\Omega(F)+8\zeta h$. Weak duality places
both orders in this interval. Conversely, if $y_E$ attains the lower
order and $x_E$ the upper, applying \eqref{eq:cross} back to $F$ gives
\begin{equation}\label{eq:frozen}
 \min_x F(x,y_E^-)\ge v_\Omega(F)-16\zeta h,\qquad
 \max_y F(x_E^-,y)\le v_\Omega(F)+16\zeta h .
\end{equation}

\section{Symmetric sections and their volume}\label{sec:sections}

By \eqref{eq:frozen}, any table meeting the tolerance
\eqref{eq:accuracy} gives us a row and a column that protect the
prefix value. To construct such a table from one payment per
round, we need to know how far we can interpolate in each direction.
The admissible displacements form a symmetric convex set. Our
main estimate in this section shows that the points at which
this set has small volume occupy little space.

\subsection{Two consequences of slice convexity}

For $z=(x,y)$ and $e=(u,v)$ in $D_z=\{e:z\pm e\in P\}$ write
\[
 G_z^g(e)=\tfrac12[g(x+u,y)+g(x-u,y)-g(x,y+v)-g(x,y-v)] .
\]
This difference is linear in the game. Adding and subtracting
$g(x,y)$ writes it as the sum of the row and column midpoint defects,
each nonnegative, even and convex in its own displacement. Write
$K_z(c)=\{e\in D_z:G_z^F(e)\le c\}$, $K_z=K_z(A(z))$,
$V(z)=|K_z|$. The volume $V(z)$ is distinct from the aggregate
value $V_t$. Displacements about $z$ are symmetric even for
asymmetric action sets. For
$z\in P_{1/2}$, \eqref{eq:slopes}--\eqref{eq:local} bound the defect
on $t_0 B_D$ by $32t_0 A(z)/h\le A(z)$, so $t_0 B_D\subset K_z$.
Section volumes are Borel by integration.

We choose the section using the prefix $F$, before we see the
curvature of the next game $g$. We will interpolate that game by
choosing the row and column independently. This requires a bound
on a product of sets, even when the section itself is not a product.

Let $B$ be a section or a contraction of one about zero, and let
$0\le s\le1$. Set $J=\max_B G_z^g$ for a convex--concave game $g$
continuous on a neighborhood of $P$. The following argument
extends control by $J$ to the product of the projections of $B$.

By separate evenness and convexity, the two coordinate projections
of $B$ are its central coordinate sections. For $u,v$ in these
respective sections, concavity bounds the four-corner average at
$(x\pm u,y\pm v)$ by the average at $(x\pm u,y)$. Subtracting the
average at $(x,y\pm v)$ shows that the mean of the two row defects
at columns $y\pm v$ is at most $G_z^g(u,0)+G_z^g(0,v)\le2J$.
Each is nonnegative, hence at most $4J$. Exchanging the variables
and negating $g$ gives the column bound.

At any such column, subtract a row support at $x$. The residuals
at opposite points are nonnegative and sum to at most $8J$.
Since the residual vanishes at $x$, convexity on the row section scaled
by $s$ bounds it by $8sJ$. Applying the same argument to
the column gives two consequences.

\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item If $d\pm e\in sB$, then $G_{z+d}^g(e)\le16sJ$. Indeed all
  points of the slice differences lie in the product of the two
  translated scaled coordinate sections, where the affine parts
  cancel separately.
\item Independent row and column laws with joint mean $z$ and support
  in that product incur interpolation error at most $16sJ$ at $z$.
  Independence allows the two residual estimates to be applied
  successively, conditioning first on the other coordinate.
\end{enumerate}
The mean alone does not suffice. Equal mass at $(1,1)$ and $(-1,-1)$
gives mean zero but payoff one in $(1+xy)/2$. Independent uniform
signs recover the value at the mean, $1/2$.

\subsection{Moving the center}

A box centered at one point must serve nearby targets as well.
We first bound the scale at a new center in terms of the threshold
at the old one. Set $C_z=C n_z$, $\ell_z=\ell/n_z$,
$\kappa_z=\ell_z^2$. For $z\in P_{1/2}$, $c\ge A(z)$ and
$d\in K_z(c)/4$ we have
\begin{equation}\label{eq:growth}
 A(z+d)\le (C_z/4)c .
\end{equation}
First move only the column. For $v$ in the column section, a
forward row step $t_0x/D$ and the two slice inequalities give
\[
 \sum_\pm x\cdot F_x(x,y\pm v)
 \le (2D/t_0)[F(x+t_0x/D,y)-F(x,y)+c]\le4Dc/t_0 .
\]
The field difference is at most $16t_0 A(z)/h$ by \eqref{eq:slopes}--\eqref{eq:local}.
Each pairing on the left is at least half the corresponding gradient
norm minus one by the polar bound before averaging. Thus each row
gradient norm is at most $12Dc/t_0$. When the row is moved by a
quarter-section displacement, the ball of radius $t_0/2$ around the
new point remains in the translated row section. The support residual
on that ball lies in $[0,8c]$ by the preceding argument with $g=F$.
Its gradient at the new point has norm at most $16c/t_0$ by secants.
The column estimate follows using $-F$. Therefore
$A(z+d)\le4h+56D^2hc/t_0\le(C_z/4)c$.

For a smaller displacement the argument works in both directions.
For $z\in\Omega$, $d\in\kappa_z K_z$ and $z'=z+d$,
\begin{equation}\label{eq:neighbors}
 z'\in P_{1/2},\quad C_z^{-1}A(z)\le A(z')\le C_z A(z),
 \qquad \ell_z K_z\subset K_{z'}\subset\ell_z^{-1}K_z .
\end{equation}
Indeed $z'$ lies in $P_{1/2}$ by convex combination, and
$n_{z'}\le2n_z$. The upper bound on $A(z')$ follows from
\eqref{eq:growth}. To go back from $z'$ we need a section there
containing $4d$. Since $d\pm4d\in5\kappa_z K_z$, consequence (i)
gives $G_{z'}^F(4d)\le80\kappa_z A(z)$. Thus \eqref{eq:growth}
applies at $z'$ with $c'=\max\{A(z'),80\kappa_z A(z)\}$ and
displacement $-d$. The inequality $A(z)\le C_{z'}c'/4$ forces
$c'=A(z')$ since $C_{z'}\le2C_z$ and $80C_z\kappa_z<1$.

For $e\in\ell_z K_z$, consequence (i) with scale
$\kappa_z+\ell_z$ now puts $e$ in $K_{z'}$, since
$16(\kappa_z+\ell_z)\le1/C_z$. In turn $d\in\ell_z K_{z'}$,
so the reverse inclusion follows using $32\ell_z\le1/C_z$.
These inclusions also ensure the required domain constraints.

\subsection{A second reciprocal moment}

The local comparison \eqref{eq:neighbors} lets us pack disjoint
copies of small sections. Counting them already costs a factor
$1/V(z)$ per unit volume. We will need to sample more densely
where the sections are small, so we must control a higher moment
of reciprocal volume before summing over depths.

\begin{lemma}\label{lem:volume}
Fix a realized prefix. On any layer of $P_{1/2}$ with $n_z=n$ and $0<c\le A(z)\le2c$,
\begin{equation}\label{eq:volume}
 \int_{\text{layer}} \frac{dz}{V(z)^2}\le (B_0 n/h)^D .
\end{equation}
\end{lemma}

\begin{proof}
For each center $z$ we construct two log-concave laws with
prescribed means and joint block covariance $\Sigma_z$. The
construction serves two purposes. A fixed contraction of the
covariance ellipsoid fits inside $K_z$, so it suffices to integrate
$(\det\Sigma_z)^{-1}$. An entropy identity then bounds this integral
by the volume swept out by the two tilt vectors. The controller
never needs to compute these laws.

Two facts about log-concave laws will be useful. Suppose a density
on a compact convex body of dimension $d$ is proportional to $e^{-W}$
with $W$ continuous convex and $\min W=0$.
Let $Z(s)=\int e^{-sW}$. Contracting toward a minimizer by $1/s$
gives $Z(s)\ge s^{-d}Z(1)$ for $s\ge1$. The right derivative at one
gives $\mathbb E W\le d$.

If $Y$ is a centered nonconstant linear functional, put
$m_1=\mathbb E|Y|$, $\sigma^2=\mathbb E Y^2$. For either choice of sign
the survival function of $\pm Y$ is log-concave by
Pr\'ekopa's marginalization theorem~\cite[Theorem~3.3]{pre} applied
to the density cut by a moving half-space. Markov's inequality
bounds the survival probability from below by $3/4$ at $-4m_1$
and from above by $1/4$ at $4m_1$. Log-concavity then bounds
the probability at $(4+8j)m_1$ by $3^{-j}/4$ for $j\ge0$.
Summing over strips gives
\[
 \sigma^2/m_1^2\le16+\tfrac12\sum_{j\ge0}(12+8j)^2 3^{-j}
 =244\le256 .
\]
Consequently $\mathbb E Y_+=m_1/2\ge\sigma/32$. Splitting at $k\sigma$
and using Cauchy--Schwarz proves
\begin{equation}\label{eq:moments}
 \Pr(Y\ge k\sigma)\ge k^2,\qquad k=1/64 .
\end{equation}

We now choose the laws so that the interaction between the players
cancels in the entropy calculation. Denote the two factors of $P$
by $P_x,P_y$. For any prescribed interior mean pair $z=(x,y)$ we
seek densities and tilts satisfying
\[
\begin{aligned}
 G(u)&=\int F(u,v)\,d\nu(v),& J(v)&=-\int F(u,v)\,d\mu(u),\\
 \mu(u)&\propto \exp((\theta_x\cdot u-G(u))/c),&
 \nu(v)&\propto \exp((\theta_y\cdot v-J(v))/c).
\end{aligned}
\]
For a fixed opposing law, the row tilt minimizes the log integral
of $\exp((\theta_x\cdot(u-x)-G(u))/c)$. The Hessian is the positive
definite covariance divided by $c^2$, and stationarity gives the
required mean. Integrating on a ball beyond the mean in the tilt
direction and using boundedness of $G$ gives coercivity uniformly
on compact sets of interior means. The response is unique and
continuous in the mean and the weak topology of the opposing law.
Indeed the functions $F(u,\cdot)$ form a compact family in the
uniform norm, so weak convergence gives uniform convergence of
the potentials. Coercivity confines the minimizing tilts to a
common compact set, on which uniqueness identifies every limit.
The column uses $J$ in the same way.

For simultaneous existence, round each response to a finite net
by a continuous partition of unity subordinate to balls of twice
the mesh. Brouwer's theorem on the product of the probability
simplices gives a rounded fixed point. Weak compactness and
vanishing rounding error on continuous tests give the desired
pair in the limit.

Write $D_s(\mu,\mu')=\int(\mu-\mu')\log(\mu/\mu')$ for symmetrized
relative entropy, using density notation. At common temperature $c$,
\begin{equation}\label{eq:entropy}
 (\theta-\theta')\cdot(z-z')
  =c[D_s(\mu,\mu')+D_s(\nu,\nu')] .
\end{equation}
Indeed, integrating each log ratio against its density difference
eliminates the normalizing constants. The remaining interaction
terms $\mp\int F\,d(\mu-\mu')d(\nu-\nu')$ cancel. Equal means
force equal laws and hence equal tilts by full support. Conversely,
equal tilts force equal means. Thus $z\mapsto\theta$ is well defined
and injective. The preceding compactness argument gives continuity
of the tilt and of the positive definite
$\Sigma_z=\operatorname{diag}(\Cov\mu,\Cov\nu)$ on $P_{1/2}$.

We need two bounds from these laws, one on the range of the tilts
and one on the size of the covariance ellipsoid. Both follow from
the estimate on $\mathbb E W$. For the row law the shifted negative
log density satisfies
\[
 c\,\mathbb E W=
 \int G\,d\mu-G(x)
 +G(x)-\inf_u[G(u)-\theta_x\cdot(u-x)] .
\]
The Jensen gap and the gap to the infimum are nonnegative and sum
to at most $Dc$. Adding the two players' Jensen gaps cancels the
joint average of $F$ and gives
\[
 \int F(u,y)\,d\mu(u)-\int F(x,v)\,d\nu(v)\le2Dc .
\]
The first integral is at least $F(x,y)$ and the second at most
$F(x,y)$. Thus $G(u)\le F(u,y)$, $G(x)\ge F(x,y)-2Dc$, and
the gap to the infimum gives
$\theta_x\cdot(u-x)\le F(u,y)-F(x,y)+3Dc$. At distance
$t_0=\beta h/(4n)$ the field difference is at most $32ct_0/h$
by \eqref{eq:slopes}--\eqref{eq:local}. Taking this step along the
row tilt and repeating for $-F$ in the column bounds each block
by $(32+12D/\beta)nc/h$. Hence $|\theta|\le Qnc/h$ on the layer.

The deviation of $F(\cdot,y)$ from its row tangent has expectation
at most $2Dc$ under $\mu$. Its closed convex sublevel of height
$8Dc/k^2$ inside $P_x$ misses mass at most $k^2/4$. By \eqref{eq:moments} its
support relative to $x$ is at least $k$ directional standard deviations
in every direction. Separation puts $x+k(\Cov\mu)^{1/2}B_p$
in that sublevel, and the column has the same conclusion for the
negative slice. Averaging opposite tangent deviations gives the two
defects. Their sum on $k\Sigma_z^{1/2}B_D$ is at most $16Dc/k^2$.
Contracting by $k^2/(16D)$ gives
\begin{equation}\label{eq:covariance}
 K_z\supset\delta\Sigma_z^{1/2}B_D,\qquad
 V(z)\ge(\delta/D)^D\sqrt{\det\Sigma_z}.
\end{equation}

To integrate the reciprocal determinant in \eqref{eq:covariance},
we compare the volume of each small piece of the layer with the
volume of its image under the tilt map. A fine grid partitions
the layer into Borel pieces. On each piece let $S$ be the positive
square root of a reference covariance there. By compactness,
continuity and positive definiteness we can take the grid fine
enough that all covariances on the piece lie between $S^2/2$ and
$2S^2$, with $|S^{-1}(z-z')|\le1$ on the piece.

For a row direction $u$, center the projection at the midpoint
of the two projected means. Cauchy--Schwarz and
$(s-t)\log(s/t)\ge2(s-t)^2/(s+t)$ give
\[
 |u\cdot(x-x')|^2\le \frac{D_s(\mu,\mu')}{2}
 \left[u^\top(\Cov\mu+\Cov\mu')u+
 (u\cdot(x-x'))^2/2\right].
\]
The bracket is at most $5u^\top S_x^2u$. Maximizing the ratio
over row directions, doing the same for the column and adding
via \eqref{eq:entropy} gives
$(\theta-\theta')\cdot(z-z')\ge(c/4)|S^{-1}(z-z')|^2$.
The pairing on the left is the inner product of
$S(\theta-\theta')$ with $S^{-1}(z-z')$. Thus Cauchy--Schwarz
makes the inverse map from $S\theta$ to $S^{-1}z$ $4/c$-Lipschitz.
A cube covering shows that a Lipschitz map of constant $b'$ on a
subset of $\RR^D$ increases volume by at most $(2Db')^D$. Applying
this bound to the inverse map and accounting for both changes of
coordinates gives, on each piece $E'$,
\[
 \begin{aligned}
 \frac{|E'|}{\det S}&\le (8D/c)^D\det S\,|\theta(E')|,\\
 \int_{E'}(\det\Sigma_z)^{-1}dz
 &\le\frac{2^D|E'|}{(\det S)^2}\le (16D/c)^D|\theta(E')|.
 \end{aligned}
\]
Since the tilt map is a continuous injection on the compact set
$P_{1/2}$, the pieces have disjoint Borel images. All lie in a
cube of side $2Qnc/h$.
The factor $c^D$ from this cube cancels $c^{-D}$ in the local
bound. Summing and applying \eqref{eq:covariance} gives
$\int_{\text{layer}} V(z)^{-2}\,dz
\le[(D/\delta)^2\,32DQn/h]^D$, as claimed in \eqref{eq:volume}.
\end{proof}

\section{Accumulated interpolation error and the observable cover}\label{sec:cover}

Lemma~\ref{lem:volume} tells us how rare small sections are at
any one time. The table adds together interpolants formed at
different times. Refining a box today leaves yesterday's error
intact. We therefore need a choice of radii for which we can
sum the errors at a fixed point over time and count the boxes
at a fixed time over the whole domain.

Put $v_0=h^{D/2}$ and
\[
 \psi(v)=\min\{v/v_0,v_0/v\}^{1/(2D)}\quad(v>0).
\]
The weight shrinks the interpolation radius for volumes on either
side of $v_0$. A large section still covers substantial volume
after shrinking. Small sections need closer spacing, but
\eqref{eq:volume} limits their total cost. The choice of exponent
$1/(2D)$ makes $\psi(v)/v$ integrable at both ends, as we need for
the sum over time. For the count in space it requires at most
the $3/2$ moment of reciprocal volume.

\subsection{Error over the lifetime of a target}

Fix a target $z\in\Omega$ and follow its section as the game
evolves. Write $K_{i-1,z},V_{i-1}(z),A_{i-1}(z)$ for the section,
volume and scale of the true prefix $F_{i-1}$. Define
\[
 J_i(z)=\max_{e\in K_{i-1,z}/(2D)} G_z^{g_i}(e).
\]
If the new game has a large defect even on this contraction of
the old section, it forces a decrease in a potential measuring
the remaining slack. We use this decrease to show that for every
prefix $j\le H$,
\begin{equation}\label{eq:bias}
 H^{-1}\sum_{i\le j}\psi(V_{i-1}(z))J_i(z)\le512D A_j(z).
\end{equation}
The threshold defining the section changes with the prefix, so
the section itself need not shrink. To compare successive rounds
at a fixed threshold, observe that the polar inequality makes
$\mathcal A_i=A_i(z)+2hi/H$ nondecreasing from $4h$, with
$A_i\le \mathcal A_i\le2A_i$. Group consecutive rounds by the
least dyadic power $W$ at least $\mathcal A_{i-1}$. Then
$A_{i-1}\le W\le4A_{i-1}$ and the distinct $W$ sum to at most
$4\mathcal A_j\le8A_j$.

Within a group, adding nonnegative defects at a fixed threshold
$W$ can only decrease the potential
\[
 Z_i=\int_{D_z} (1-G_z^{F_i}(e)/W)_+\,de .
\]
Write $K'=K_z^{F_{i-1}}(W)$ for the section at this threshold.
Convex scaling and layer integration imply
\[
 V_{i-1}/(D+1)\le |K'|/(D+1)\le Z_{i-1}
 \le |K'|\le4^D V_{i-1}.
\]
Indeed each level at $sW$, $0\le s\le1$, contains $sK'$.

Suppose $J_i>0$. A maximizer $e_*$ lies in the interior of $D_z$
because we contracted the section by $1/(2D)$. A supporting gradient
$u$ of the new defect there satisfies $u\cdot e_*\ge J_i$, so $u\ne0$.
On the translated half-section
\[
 e_*+(1-1/D)(K'\cap\{e:u\cdot e\ge0\})
\]
the new defect is therefore at least $J_i$. Symmetry and
$(1-1/D)^D\ge1/4$ give this set volume at least $|K'|/8$.
Since $e_*\in K'/(2D)$, the set lies in $(1-1/(2D))K'$,
where the old integrand is at least $1/(2D)$. A single defect
is at most one and $HW\ge2D$, so truncation leaves the drop
unchanged there. Hence
\[
 (Z_{i-1}-Z_i)/Z_{i-1}\ge J_i/(8HW),
\]
also true for $J_i=0$. The radius $1/(2D)$ leaves room to translate
a constant fraction of $K'$ in every dimension. At full radius,
even the convex defect $(1-m(1-|u|))_+$ on $[-1,1]$ has maximum
one on a support of relative length only $1/m$ for $m>1$.

Summing the relative drops directly would introduce the logarithm
of the ratio of the initial and final potentials. Weighting them
avoids this loss. Indeed, $\psi(V_{i-1})\le2\psi(Z_{i-1})$ by the
volume comparison, and $\psi(v)/v$ is decreasing. Thus on each group
\[
 \sum_i\psi(Z_{i-1})\frac{Z_{i-1}-Z_i}{Z_{i-1}}
 \le\int_0^\infty\psi(v)\,dv/v=4D .
\]
Combining the last two displays bounds the group's contribution
to \eqref{eq:bias} by $64DW$. Summing over $W$ proves the claim
without any knowledge of the final section.

\subsection{The spatial cost of the volume weight}

Now fix the prefix and let the target vary. When we shrink the
radius by $\psi(V(z))$, the reciprocal volume grows by a factor
$\psi(V(z))^{-D}$. Even with the depth factors needed for packing,
we have
\begin{equation}\label{eq:integral}
 I=\int_{P_{1/2}}\frac{n_z^{10D}}{V(z)\psi(V(z))^D}\,dz
 \le (2^{15}G_0)^D h^{-D/2}.
\end{equation}
On the slab $n_z=n\ge2$ write $u=V(z)/v_0$. The slab volume $m_n$
is at most $D(2D)^D(2/n)^L$, since $t(z)<(2/n)^L$ and the
complement of $(1-s)K$ in $K$ has volume at most $Ds|K|$.
The slab $n=1$ is null. By \eqref{eq:slopes} at most $2Ln$
dyadic layers starting at $2h$ suffice to reach $8D n^Lh$.
Applying \eqref{eq:volume} on each layer gives
\[
 m_n\le G_0^D(2/n)^L,\qquad
 \int_{n_z=n}u^{-2}dz\le2Ln(B_0 n)^D\le(G_0 n^2)^D .
\]
Now $1/(u\psi(v_0u)^D)=\max(u^{-1/2},u^{-3/2})\le1+2u^{-3/2}$.
H\"older bounds the slab contribution to $v_0 I$ by
\[
 n^{10D}\big[m_n+2m_n^{1/4}(G_0 n^2)^{3D/4}\big]
 \le3G_0^D n^{12D}(2/n)^{L/4}.
\]
For $n=2^{j+1}$, $j\ge0$, the ratio is $2^{-20D}$ because
$L=128D$. The sum is at most $6G_0^D2^{12D}\le(2^{15}G_0)^D$,
which proves \eqref{eq:integral} without a logarithmic factor
for the number of layers.

\subsection{Recovering directions from the table}

Both estimates use the true prefix, which the controller never
sees. To approximate each $K_z$ from the table, we test candidate
directions separately in the row and column spaces.
The product grid is $\mathcal Z=\Omega\cap s\mathbb Z^D$ with
$s=\beta h/(64DN)$. Extend any grid table to $P$ by taking a
nearest point on each side, with fixed tie breaking. The distance is at most
$4D\beta h/N$. Indeed, multiply a point in $P$ by $1-2\beta h/N$.
Its depth is at least $b+\beta h/(2N)$ since $b\le1/4$.
Rounding to the lattice costs at most $Ds$ and keeps it inside
$\Omega$. The contraction itself costs at most $2\sqrt2 D\beta h/N$.

On round $i$ suppose the old extended table $E$ satisfies
\eqref{eq:accuracy} for $F_{i-1}$, the prefix used in all sections
and scales below. For each target $z\in\mathcal Z$ the controller
enumerates lattice displacements in each separate block with
$z\pm e\in P$. It keeps those satisfying both tests
\[
 \widehat A(z\pm e)\le128C_z\widehat A(z),\qquad
 G_z^E(e)\le256C_z\widehat A(z).
\]
A small estimated defect could simply reflect large errors at the
endpoints. The first test limits those errors before we use the
second test. Every lattice point of the corresponding quarter-section
passes both tests. Indeed, \eqref{eq:growth} bounds the endpoint scales by
$C_z A(z)$, so \eqref{eq:accuracy}--\eqref{eq:proxy} bound the
left sides by $2C_z A(z)$ and $[1+\eta(C_z+1)]A(z)$.

Conversely, a retained displacement has endpoint scales at most
$8192 C_z A(z)$ by the first test. Its true defect is therefore at
most $[512C_z+\eta(8192C_z+1)]A(z)\le2^{16}C_z A(z)$ by the
second. Convex scaling puts it in $2^{16}C_z K_z$.

To turn the retained directions into a box, the controller starts
in each block with any basis of retained vectors. It replaces a
column whenever a retained vector more than doubles the absolute
determinant. The final bases form a block diagonal matrix $B_z$.
Write $L_z=B_z[-1,1]^D$ and $U_z=U_0 n_z$. Then
\begin{equation}\label{eq:basis}
 K_z/16\subset L_z\subset U_z K_z .
\end{equation}
Indeed one eighth of each coordinate section lies in the convex hull
of retained lattice vectors. Its bracketing lattice corners are at
distance at most $Ds\le t_0/16$ and lie in the quarter-section.
This proves full rank. At termination Cramer's rule gives coordinates
of magnitude at most two for every retained vector. Combining the two
projections proves the inner bound, and summing $D$ signed scaled
columns proves the outer one.

\subsection{Choosing the boxes}

The controller can now estimate the weight from the observable
volume $|L_z|=2^D|\det B_z|$. We use two radii. The larger radius
$\nu_z$ determines which targets can share an interpolant, and the
smaller radius $\tau_z$ will let us count the boxes. Define
\[
 \xi_z=\frac{\psi(|L_z|)}{\sqrt{U_z}},\quad
 \nu_z=\frac{\eta\,\xi_z\ell_z^2}{2^{26}D^2 n_z U_z},\qquad
 \tau_z=\nu_z\ell_z^2/2^{12}.
\]
If two volumes are within a factor $b'^D$ of one another, their
$\psi$ values are within a factor $\sqrt{b'}$. In particular
$\psi(V(z))/U_z\le\xi_z\le\psi(V(z))$ by \eqref{eq:basis}.
The controller scans the targets in decreasing order of $\nu_z$,
breaking ties deterministically. Each uncovered target $w$ becomes
the center of a box $w+\nu_w L_w$. A target belongs to the first
box that covers it.

For $z=w+\nu_w B_w u$, $u\in[-1,1]^D$, assign to the corner
$w+\nu_w B_w\sigma$ labeled $(w,\sigma)$, $\sigma\in\{-1,1\}^D$,
weight $\prod_{d=1}^D\big((1+\sigma_d u_d)/2\big)$, and zero to
all labels of other boxes.
Because the basis respects the two blocks, these weights give
independent row and column choices with joint mean $z$. All boxes
lie in $P$ since $\nu_w U_w\le\kappa_w$. By \eqref{eq:neighbors},
every corner differs from its target by a vector in
\[
 2\nu_w U_w\ell_w^{-1}K_z\subset\lambda_z K_z,\qquad
 \lambda_z=\frac{\eta\,\psi(V(z))}{2^{24}D^2 n_z}.
\]
Here $n_z\le2n_w$ and $\xi_w\ell_w\le\psi(V(z))$.
Consequence (ii) of Section~\ref{sec:sections} on $K_z/(2D)$
at relative scale $2D\lambda_z\le1$ bounds the absolute error
on round $i$ by $32D\lambda_z J_i(z)$. The factor $\psi(V(z))$
in $\lambda_z$ is exactly the weight in \eqref{eq:bias}. Thus the
sum of absolute interpolation errors at each grid target, divided
by $H$, is at most
\begin{equation}\label{eq:interpolation}
 \eta A_j(z)/(1024 n_z)
\end{equation}
through any prefix $j$ whose preceding tables were accurate.
This bound allows the cover to change on every round.

\subsection{Packing with unequal radii}

The covering boxes can overlap, but the smaller sets
$w+\tau_w K_w$ are disjoint. This is where the order of the scan
matters. Suppose two such sets meet, with $w$ chosen before $u$.
Applying \eqref{eq:neighbors} from both
centers to the intersection point puts the depth indices within
a factor of four and gives $K_u\subset4\ell_w^{-2}K_w$.
The scan order gives $\nu_u\le\nu_w$, hence $\tau_u\le16\tau_w$.
It follows that
$u-w\in65\tau_w\ell_w^{-2}K_w\subset(\nu_w/16)K_w\subset\nu_w L_w$.
The earlier box would already have covered $u$.

We can now bound the number of centers by integrating over these
disjoint sets. On $w+\tau_w K_w\subset P_{1/2}$ the index is at
least $n_w/2$, the section volume at most $\ell_w^{-D}V(w)$ and
the weight $\psi$ at most $\ell_w^{-1}\psi(V(w))$ by
\eqref{eq:neighbors}. The contribution to \eqref{eq:integral}
is at least
\[
 \left((n_w/2)^{10}\ell_w^2\tau_w/\psi(V(w))\right)^D
 \ge(c_0 n_w)^D .
\]
The last inequality substitutes
$\tau_w\ge\eta\psi(V(w))\ell_w^4/(2^{38}D^2 n_w U_w^2)$.
There are $2^D$ labels per box, with coincident corners kept distinct.
We give each label weight $n_w^2$ to offset the depth factor in
\eqref{eq:accuracy}. Since $n_w^2\le n_w^D$,
disjointness and \eqref{eq:integral} give
\begin{equation}\label{eq:cap}
 M_i=\sum_{(w,\sigma)} n_w^2\le 2^D c_0^{-D} I
 \le M=R_0^D h^{-D/2}.
\end{equation}
Thus the radii that keep the cumulative bias within
\eqref{eq:interpolation} at every prefix also keep the sampling
cost within \eqref{eq:cap} on every round.

\section{Sampling, payment control and the anytime policy}\label{sec:play}

The cover tells us where to measure, but each measurement uses a
round of play. Sampling near a corner of a box may take the total
payment farther from the value we are trying to track. We reserve
a small fraction of rounds for measurement and use the rest to
control the discrepancy. To dispense with advance knowledge of
the horizon, we let several tables collect observations over
overlapping intervals.

\subsection{A single draw for all table entries}

For a table with horizon $H$, we set the sampling fraction equal
to the bandwidth $h$. The controller chooses the finest power of
four $h=4^{-m}$ satisfying
\begin{equation}\label{eq:budget}
 h\le h_{\max}=1/[256(D+6)],\qquad
 H h^{D/2+3}\ge P_D^D\Lambda(H).
\end{equation}
If there is no such $h$, we bound the cost by the full horizon.
Otherwise $Hh\ge D$, $Hh^4\ge1$ and, by \eqref{eq:cap},
\[
 Hh^3\ge 2^{14}\eta^{-2}M\Lambda(H).
\]
The number of grid points and the number of candidate vectors per
target per side are each at most
\begin{equation}\label{eq:grid}
 N_0=(8D/s)^D\le(1024D^2/\beta)^D h^{-D-1}\le H^2 .
\end{equation}
Indeed $N\le2h^{-1/L}$, and $P_D^2\ge1024D^2/\beta$. Also
$M\ge N^2$ by \eqref{eq:parameters} and $D/2\ge2/L$.

The table starts at zero. On an active round the controller
measures with probability $h$, selecting a label $(w,\sigma)$ with
conditional probability $n_w^2/M_i$ and playing its corner plus $U$.
Every target $z$ receives the increment $I_{i,z}/H$, where
\[
 I_{i,z}=p_{z,w,\sigma}\,\frac{M_i}{h n_w^2} f_i(X_i,Y_i)
\]
and $p_{z,w,\sigma}$ is its interpolation weight for that label.
Off measurement, $I_{i,z}=0$. On an omitted round both the update
and its target field are zero. Several tables can share an assignment
draw as long as each has this conditional marginal law.

The concentration argument needs a bound on the size of every
update, even after an earlier estimate has failed. Before the draw,
the controller stops a table if any tested proxy is nonpositive,
a basis is missing, a box leaves $P$, the cap fails, or an
assignment violates $n_z/2\le n_w\le2n_z$.
By convexity it suffices to check the corners for containment.
A stopped table has zero updates and means. It still receives
its assigned probability and uses feasible default plays on its
measurement events, so stopping leaves the probabilities of the
other tables unchanged.

Conditional on the past and field, the inverse probability cancels
the chance of selecting each label. Thus on an active round before
stopping,
\[
 \EE_i I_{i,z}
 =\sum_{(w,\sigma)}p_{z,w,\sigma}\,g_i(w+\nu_w B_w\sigma).
\]
The conditional mean is therefore the interpolant in the assigned
box. The update variable is nonnegative, bounded by
$B_z'=4M/(h n_z^2)\ge1$, and has mean at most one. Its centered
difference thus has magnitude and conditional second moment at
most $B_z'$. Both bounds continue to hold after stopping.

For centered increments $X_i$ satisfying these two bounds with
$B'\ge1$, the $j$-th conditional absolute moment is at most
$(B')^{j-1}$ for $j\ge2$. The exponential series bounds the
conditional moment generating function by $\exp(2s^2B')$ for
$|s|\le1/(2B')$. Iterating at $s=\pm\gamma/(4B')$ gives, for
each $t\le H$ and $0<\gamma\le1$,
\begin{equation}\label{eq:tail}
 \Pr\left\{\left|\sum_{i\le t}X_i\right|\ge\gamma H\right\}
 \le 2\exp(-H\gamma^2/(8B')).
\end{equation}

With $\gamma=\eta h/(4n_z)$, the depth factors in
$H\gamma^2/(8B_z')$ cancel. The exponent is at least
$\eta^2 Hh^3/(512 M)\ge32\Lambda(H)$. A union bound over the
fixed grid \eqref{eq:grid} and the prefixes costs at most
$2H^3 2^{-32\Lambda(H)}\le(H+1)^{-2}$. We need no union bound
over covers. At a fixed target the conditional mean depends on
the observed past, but the bound on the centered increment holds
for every cover that passes the tests.

On the complementary event we prove \eqref{eq:accuracy} by
induction. The zero table is exact. If the table was accurate
through the preceding round, it passes the stopping tests and
\eqref{eq:interpolation} applies to the realized sequence of covers.
At each grid point the sampling and interpolation errors therefore
sum to at most $\eta h/(4n_z)+\eta A_j(z)/(1024n_z)$. At a general point
of $P$, the nearest grid index is within a factor of two and its
scale within a factor of eight by \eqref{eq:local}. The true field
changes by at most $64D\beta A_j(z)/n_z$ along the segment by
\eqref{eq:slopes}--\eqref{eq:local}. In units of $A_j(z)/n_z$,
the total is at most $\eta/4+16\eta/1024+64D\beta<\eta$.
This closes the induction and rules out a first stop.

\subsection{Play within an epoch}

Suppose the controller has paid too much. Why freeze a column
when it is the row player who wants to pay less? A column that
protects the old value gives a lower bound on the growth of the
benchmark in terms of the best fixed row against that column.
Learning a row against the same column lets us compare the growth
of the payment with this lower bound. If the controller has paid
too little, the players exchange roles.

On an epoch $(a_0,H]$ the governing table may already have observed
earlier rounds. Write $W_j=H v_\Omega(F_j)$ including exactly that
table's history. At round $i$ the controller enters high mode if
$S_{i-1}\ge H\underline v(E)$ for the current table and low mode
otherwise. It resets at the start of the epoch and at each mode
change. On a high reset after $j$ it freezes $y_E^-$ from
\eqref{eq:frozen} and starts the row at zero to minimize the losses
$c_i(u)=g_i(u,y_E^-)$. In low mode it freezes $x_E^-$ and starts
the column at zero with losses $c_i(v)=1-g_i(x_E^-,v)$.

The mode and intended pair of centers $z_i$ are fixed before the
assignment draw. With predictable probability $\pi_i\ge1/2$ the
controller exploits by playing $z_i+U$. Otherwise it makes the
assigned measurement. Feasible defaults apply after a failure.
For the moving side with current center $u_i$, exploitation yields
the score vector
\[
 d_i=\frac{\mathbf 1_{\text{exploit}}}{\pi_i}\,Y_i'
 \left(\frac{(L-1)\operatorname{sign}(U_d)}
 {h(1-|U_d|/h)}\right)_{d\ \text{moving}},
\]
where $Y_i'$ is the payment for the row and its complement for the
column. We set the vector to zero off exploitation and at null
endpoint events. In coordinatewise integration by parts the
endpoint terms vanish with the density and the terms at zero
cancel. Conditioning on the past and field gives
\[
 \mathbb E_i d_i=\nabla c_i(u_i),\qquad
 \mathbb E_i |d_i|^2\le4DL^2/h^2 .
\]
Indeed the unweighted score has second moment per coordinate
$L(L-1)^2/((L-2)h^2)\le2L^2/h^2$. The score can be unbounded,
so we work directly with this second moment.

Let $\alpha=h/(L\sqrt H)$. For the moving block let $Q'$ be the
convex hull of its grid. An approximate projection suffices for
the next center $u_{i+1}\in Q'$, with
\[
 (u_{i+1}-(u_i-\alpha d_i))\cdot(u_{i+1}-u)\le\alpha h
 \qquad(u\in Q').
\]
We include the last update in the analysis even when a reset
discards it. Telescoping squared distances on each reset interval
gives, uniformly for $u\in Q'$,
\[
 \sum_i d_i\cdot(u_i-u)
 \le D^2/(2\alpha)+(\alpha/2)\sum_i|d_i|^2+Hh .
\]
For a comparator $u$ anywhere in the corresponding factor of $\Omega$,
a grid point within $4D\beta h/N$ of $(1-h)u$ is a convex combination
$(1-h)u+h u'$ with $u'$ in that factor, since its inradius is at
least $1/2$. This costs at most another $Hh$ in true losses.

We will need the comparison on the interval following the last
reset. Which reset is last depends on future payments, so
conditioning on that reset could change the mean of a score. The
best comparator on the interval is also chosen in hindsight. We
handle both choices by bounding maxima over prefixes before any
such conditioning. For each mode extend $d_i-\mathbb E_i d_i$ and
its inner product with $u_i$ by zeros outside the mode. By
orthogonality and Doob's $L^2$ maximal inequality the expected
maxima of the norm and absolute value of their partial sums are
at most $4\sqrt D L\sqrt H/h$ and $4D^{3/2}L\sqrt H/h$,
respectively. An interval costs at most twice each maximum, with
a further factor $D$ on the vector bound for the comparator.
Summing over both modes costs at most $32D^{3/2}L\sqrt H/h$.
Convexity gives the gradient comparison, and the sum of squared
scores over the epoch dominates the sum over any interval.
Consequently a single nonnegative random variable bounds the true
cost excess over the best fixed action on every reset interval.
Its expectation is at most
\begin{equation}\label{eq:scorecost}
 (D^2/2+2D+32D^{3/2})L\sqrt H/h+2Hh .
\end{equation}
This estimate does not require an accurate table. After a stop,
the strategy can continue to play with bounded centers and
arbitrary frozen grid actions until the next reset. Accuracy is
needed when we invoke \eqref{eq:frozen}. The payment martingale
and the conditional mean on exploitation likewise bound the
difference between actual payments and the sum of intended
$g_i(z_i)$ on any interval by
$\sum_{i>a_0}(1-\pi_i)$ plus a nonnegative random error of
expectation at most $4\sqrt H$.

We can now compare increments on the event of table accuracy.
On a high interval $(j,t]$ beginning with a reset at $j$ and
with frozen column $v$, \eqref{eq:frozen} gives
\[
 W_t\ge \min_x\sum_{i\le t}g_i(x,v)
 \ge W_j-16\zeta hH+\min_x\sum_{j<i\le t}g_i(x,v).
\]
Thus the payment increment is at most the benchmark increment plus
$16\zeta hH$, the cost error and the payment error. In low mode the
corresponding upper bound on $W_t$ uses a maximum against the frozen
row, giving the reverse payment inequality by the complement loss.

It might seem that we must add the errors over all resets. For
any terminal time $t$ in the epoch, however, the last interval
$(j,t]$ suffices. If it is high and $j>a_0$, the preceding low
decision gives
$S_j-W_j\le8\zeta hH+1$ by \eqref{eq:cross} and the increment
bounds. If $j=a_0$, we can charge $|S_{a_0}-W_{a_0}|$ instead.
The increment comparison now bounds the excess at $t$, while
the last high decision itself gives $S_t-W_t\ge-8\zeta hH-1$.
Low mode reverses the signs. Hence the absolute error increases
by at most $1+24\zeta hH$ plus the two random errors and the
assignment cost, independently of the number of resets.

\subsection{Overlapping horizons and a single assignment draw}

Starting a fresh table at each doubling would lose information
about the earlier games. In the example opening
Section~\ref{sec:intro}, each half has value zero, yet the full
game has positive value. We therefore start each future table
early enough that the omitted prefix costs at most the error
budget of its own epoch.

For dyadic horizons $H=1,2,4,\ldots$, define
\[
 h_*(H)=(P_D^D\Lambda(H)/H)^a .
\]
Write $h_H$ for the chosen bandwidth when \eqref{eq:budget} is
feasible. Then $h_*(H)\le h_H<4h_*(H)$, and otherwise
$4h_*(H)>h_{\max}$. A feasible table is active exactly for
$\lfloor Hh_H\rfloor<i\le H$, setting earlier fields to zero.
Thus activity implies $i>H^\rho$, and only finitely many tables
need consideration. A single draw assigns probability $h_H$ to
each active table and the remainder to exploitation. Stopped
tables retain their assignment. For any feasible dyadic $H$,
\[
 \sum_{\substack{K'\ge H\\\text{dyadic, feasible}}} h_{K'}
 \le 4h_H\sum_{j\ge0}[(1+j)2^{-j}]^a
 \le (32/a)h_H=16(D+6)h_H .
\]
Indeed $1+j\le2\cdot2^{j/2}$ and $1-2^{-a/2}\ge a/4$.
Taking the smallest feasible horizon gives total measurement
probability at most $1/16$, leaving more than the required
$\pi_i\ge1/2$ for exploitation.

On $H/2<i\le H$ the table for horizon $H$ governs play, with a
forced reset at the start. We take the left endpoint to be zero
at $H=1$. If the governing table is missing, the controller uses
zero centers on exploitation. Every feasible governing table is
already active. For such a table, \eqref{eq:transfer} and the cost
of deleting the initial segment give
$|W_t-V_t|\le(b+h_H)H$ throughout the epoch, including both endpoints.
This comparison applies twice, at the start and end of the
interval being bounded. On table failure the absolute discrepancy
can increase by at most $H$. Combining \eqref{eq:scorecost},
$Hh_H^4\ge1$, the assignment bound and the failure probability,
the expected increase over any partial epoch is at most
\[
 \begin{aligned}
 &1+24\zeta h_H H+2(b+h_H)H+16(D+6)Hh_H\\
 &\quad +(D^2/2+2D+32D^{3/2})L\sqrt H/h_H
 +2Hh_H+4\sqrt H+H/(H+1)^2\\
 &\qquad\le 2^8(D+6)^2 L Hh_H .
 \end{aligned}
\]
Since the random errors were bounded in expectation unconditionally,
they may depend on the event of table accuracy. For an infeasible
epoch the increase is at most $H\le 1024(D+6)Hh_*(H)$. In either
case the cost is at most $2^{12}(D+6)^2 L P_D^2 H^\rho\Lambda(H)^a$,
since $Da<2$.
The last governing horizon is less than $2T$. Summing over the
dyadic horizons using $\Lambda(H)\le2\Lambda(T)$ and
$\sum_{H\le2T}H^\rho\le8T^\rho$ gives the upper bound of
Theorem~\ref{thm:main}, with the trivial cap $T$.

The same calculation explains the polynomial dependence on
dimension. Taking the power $a$ in the bandwidth replaces $P_D^D$
in the budget by $P_D^{Da}\le P_D^2$ in regret. Using the tilt
estimate $2(32+12D/\beta)\le128D/\beta$ in \eqref{eq:parameters}
gives
\[
 \begin{aligned}
 G_0&=2^{111}D^{11}+4D^2,\qquad c_0=2^{-631}D^{-55},\\
 P_D&=2^{731}D^{61}G_0\le2^{843}D^{72},\\
 C(D)&\le 2^{1713}(D+6)^2 D^{145}\le 2^{1717}D^{147}.
 \end{aligned}
\]
The more conservative tilt radius $128D^2/\beta$ gives
$2^{1713}(D+6)^2D^{147}$ before absorbing the quadratic factor.
Both estimates concern dimension growth, with large numerical
constants.

\subsection{Real-arithmetic implementation}\label{sec:complexity}

The policy exists for each fixed body. To count the operations
needed to implement it, we assume that the two John normalizations
and exact membership oracles for the normalized bodies are supplied.
We use real arithmetic, comparisons, logarithms, exponentials,
square roots and uniform draws. Membership in homothetic copies
determines all grid and dyadic depth tests. We test the zero copy
separately.
Kernel draws use a fair sign and $h(1-U^{1/L})$ for a uniform $U$.
At $U=0$ the power is zero and no logarithm is evaluated.
A single uniform draw and a scan of cumulative probabilities
select a label. The bandwidth test precedes enumeration and uses
integer powers since $h$ is a power of four. Powers of two up
to $2H$ determine $\Lambda(H)$ by comparisons.

By \eqref{eq:grid}, even full scans for nearest points and both
pure orders are polynomial in $H,D$, as are the $2^D\le N_0$
corner checks per target. The enclosing lattice boxes themselves
have at most $N_0$ candidates per scan, including rejected points.
Each depth search stops by $N$, and each grid update uses stored
assignments and the one observed payment.

Greedy rank tests find an initial basis. The absolute determinant
of a nonsingular block of dimension $d$
is initially at least $s^d$ and never exceeds $(2D)^d$. Each
replacement more than doubles it, so at most
$1+d\log_2(2D/s)$ replacement scans suffice.

Even for an unbounded score we can control the number of grid
scans needed for approximate projection. For $v=u_i-\alpha d_i$
the objective is $|w-v|^2/2$ on $Q'$. Minimizing $(w-v)\cdot u$
over grid points gives the largest gap $(w-v)\cdot(w-u)$,
which dominates suboptimality. One full
step toward that minimizer gives suboptimality at most $2D^2$
by the quadratic expansion, regardless of $|d_i|$. While the gap
exceeds $\epsilon=\alpha h$, a step of size $\epsilon/(4D^2)$
toward the new minimizer decreases the objective by at least
$\epsilon^2/(8D^2)$. Thus even an unbounded score requires only
polynomially many steps. At time $i$ it suffices to test dyadic
horizons up to $i^{1/\rho}\le i^{4/3}$ and $m\le\log_2 H$.
Fixed finite orders resolve all ties, including those in the
sort by box radii. This count excludes bit complexity and the
construction of John maps.

\subsection{A product of simplices in place of the corners}

The interpolation argument uses independence across the two
blocks and a prescribed mean in each. This leaves room to reduce
the number of labels per center to $(p+1)(q+1)$.
In a block of dimension $d$, the simplex with vertices
$v_0=-\mathbf 1$ and $v_j=v_0+2d e_j$ contains $[-1,1]^d$.
Indeed for $u$ in the cube take weights $(1+u_j)/(2d)$ on
$v_j$, $1\le j\le d$, and the remaining nonnegative weight on
$v_0$. These have barycenter $u$. Each vertex has sup norm at
most $2D$. Independent barycentric choices across the blocks
preserve the two conditional means needed for interpolation.

For this variant we divide both the box radii $\nu_w$ and the
packing radii $\tau_w$ of Section~\ref{sec:cover} by $2D$. We
cover by the smaller boxes and use the product simplex in their
coordinates. Its vertices remain in the original larger box at
that center, so the bound on the distance from corner to target
and \eqref{eq:interpolation} still apply. With both radii reduced,
disjointness is unchanged. The bound in \eqref{eq:cap} loses
only a factor $(2D)^D$ since $(p+1)(q+1)\le2^D$. The controller
checks containment of the actual simplex vertices on each round.
It suffices to replace $R_0,P_D$ by $2D R_0,2D P_D$ respectively
in the cap and budget. This reduces the work per center, but the
larger bound on the number of centers precludes any general saving
in the running time estimate. Our main constants use boxes.

\section{Smooth lower bounds and the cost of a continuation}\label{sec:lower}

The upper bound pays a logarithm for accuracy at every point
of the table. Yet the loss concerns a single number. Could a
controller avoid this cost by predicting just the terminal value?
In the oblivious experiment of Wu and Peng~\cite[Theorem~3]{wp},
a continuation makes one expensive region decisive. We show that
letting the adversary select the region after observing the prefix
forces simultaneous accuracy, even though the controller faces
only one continuation.

\subsection{The observation law and a packing}

We keep the dependence on the shape of the domain explicit through
the constants
\[
 d(s)=\frac{1}{4096\cdot144\cdot1024\,s^4},\qquad
 c(s)=\min\{d(s)/8,(d(s)/8)^4/(4s)\}.
\]
For $s\ge1$ the second term gives $c(s)=c(1)s^{-17}$.
We use $s=D$ for the John bodies and $s=1$ for unit balls.
In this section alone, rescaling both factors by $1/s$ puts each
inside its unit ball with an included ball of radius $1/s$.
Write $z=(x,y)$ in these coordinates. The smoothness bounds below
hold in these and in the John coordinates, since the rescaling
has operator norm at most one.

The controller observes an exact payment. To limit what it learns
from a visit, we randomize the fields themselves. The mean varies
linearly in the parameter, whereas relative entropy grows at most
quadratically in the difference between parameters.
For uniform $U$ on $[0,1]$, $b_\theta(U)=U+\theta U(1-U)$,
$0\le\theta\le1/2$, has mean $1/2+\theta/6$ and density
$p_\theta(w)=((1+\theta)^2-4\theta w)^{-1/2}$ on $[0,1]$.
It lies between $2/3$ and $2$. At fixed $w$ the inverse satisfies
$|\partial_\theta U|\le1/2$ by the Jacobian
$1+\theta(1-2U)\ge1/2$. Differentiating the log Jacobian gives
$|\partial_\theta\log p_\theta|\le3$ and
$|\partial_\theta p_\theta|\le6$. By $\log u\le u-1$ the relative
entropy of two such laws is at most
$\int(p_\theta-p_{\theta'})^2/p_{\theta'}\le54(\theta-\theta')^2$.

Let $T\ge2$, $n=\lfloor T/2\rfloor$, $m'=T-n$,
$\alpha_0=1/(4096s^2)$ and initially $r_0=T^{-1/(D+6)}/(32s)$.
The construction also works for any $0<r_0\le1/(16s)$, with
separation $n\alpha_0r_0^2/48$. We place the hidden perturbations
away from $x=0$, where both the cost of a visit and the curvature
in the column can be bounded below. A maximal $2r_0$-separated
set of centers $z_i$ in the joint ball
of radius $1/(8s)$ about $(e_1/(2s),0)$ has size
$M'\ge(16s r_0)^{-D}$ by covering. Its open $r_0$-balls $A_i$
are disjoint, lie in the domain and satisfy $|x|\ge1/(4s)$.
Set
\[
 H_0(z)=|x|^2(1-|y|^2/4),\qquad
 H_i(z)=H_0(z)+\alpha_0 r_0^2(1-|z-z_i|^2/r_0^2)_+^3 .
\]
The base Hessian has blocks $2(1-|y|^2/4)I,-|x|^2 I/2,-xy^\top$
for row, column and cross terms. The signed diagonal margins on
each support are at least $3/2,1/(32s^2)$. The added Hessian there
is $\alpha_0[-6(1-|w|^2)^2 I+24(1-|w|^2)ww^\top]$ with
$w=(z-z_i)/r_0$. It vanishes at the join and has norm at most
$30\alpha_0<1/(32s^2)$. Thus all shapes are convex--concave. Their
ranges lie in $[0,2]$. The base gradient
$(2(1-|y|^2/4)x,-|x|^2y/2)$ and Hessian have norms at most three,
and the bump gradient has norm at most $6\alpha_0r_0$.

\subsection{Stopping or selecting a bump in advance}

The controller faces a choice during the prefix. If the game
ends with constant fields, visits to the packed regions are costly.
But a linear continuation can put a saddle of the mean aggregate
at the center of a region the controller rarely visits.

For a fixed policy let $B$ be its worst expected absolute error on
deterministic oblivious smooth games. The first $n$ fields are
$b_{H_j(z)/8}(U_t)$ for independent pre-drawn uniforms and $j=0$
or $i$. The multiplier on each shape is at most $1/32$, so the fields
and gradients are $1$-Lipschitz. For the null prefix $j=0$ followed
by constants $1/2$, the saddle $(0,0)$ makes the realized excess
nonnegative. Its expectation $B_{\mathrm{stop}}\le B$ satisfies
\[
 B_{\mathrm{stop}}=\tfrac1{48}\mathbb E_0\sum_{t\le n}H_0(X_t,Y_t)
 \ge(1024s^2)^{-1}\sum_i\mathbb E_0\#\{t\le n:(X_t,Y_t)\in A_i\}.
\]
Some index $i$ thus has null expected count at most
$1024s^2 B_{\mathrm{stop}}/M'$. Since this choice depends only
on the policy and the null law, we can fix the index before
play. Both prefixes receive the same linear continuation
\[
 f_t(z)=1/2-\frac{n}{48m'}\nabla H_0(z_i)\cdot z .
\]
Its slope is at most $3/48$, so the range and smoothness conditions
hold. For the two laws $Q_0,Q_i$ of the policy seed, actions and
payments, the suffix kernels agree at common histories. Only prefix
visits to $A_i$ contribute relative entropy, at most
$54(\alpha_0r_0^2/8)^2$ each. The chain rule and the null visit
bound give
\begin{equation}\label{eq:information}
 {\KL}(Q_0\Vert Q_i)
 \le864s^2\alpha_0^2 r_0^4 B_{\mathrm{stop}}/M' .
\end{equation}

The slope of the continuation cancels the slope of the mean
prefix at the chosen center. Indeed, the two mean aggregates are
$T/2+(n/48)(H_j(z)-\nabla H_0(z_i)\cdot z)$, $j=0,i$.
The bump gradient vanishes at $z_i$, so both have a saddle there
by stationarity. Their values differ by
$\Delta=n\alpha_0 r_0^2/48\ge d(s)T^\rho$ for the initial choice
of $r_0$. Each realized aggregate differs from its mean in
supremum norm by at most
\[
 \left|\sum_{t\le n}(U_t-1/2)\right|+
 \tfrac14\left|\sum_{t\le n}(U_t(1-U_t)-1/6)\right|,
\]
with expectation at most $\sqrt T$ by independence. By value
stability, the expected distance of $S_T$ to the corresponding
mean-game value is at most $B+\sqrt T$ under each law. On the
common part of the laws the two distances sum to at least $\Delta$
by the triangle inequality. Hence
\begin{equation}\label{eq:testing}
 2B+2\sqrt T\ge\Delta(1-\TV(Q_0,Q_i)).
\end{equation}
We can now see why the radius was chosen this way. At error of
order $Tr_0^2$, the information bound in \eqref{eq:information}
is of order $Tr_0^{D+6}$ at fixed dimension. More precisely, if
$B<d(s)T^\rho/8=\alpha_0Tr_0^2/1152$, the right side of
\eqref{eq:information} is at most
\[
 (864/1152)s^2\alpha_0^3\,\frac{16^D}{32^{D+6}s^6}<1/16 .
\]
Thus $\TV(Q_0,Q_i)\le\sqrt{\KL(Q_0\Vert Q_i)}<1/4$,
where the first inequality follows by factoring the density
difference into the sum and difference of the square roots and
using $-\log u\ge1-u$. For $T\ge(8/d(s))^4$,
$2\sqrt T\le d(s)T^\rho/4$, contradicting \eqref{eq:testing}.
For smaller horizons a fair sign on $1/2\pm x_1/4$ in the first
round and constants thereafter give expected gap at least $1/(4s)$
by the included ball. All these tests average deterministic
oblivious sequences. This proves the oblivious lower bound,
including $T=1$.

\subsection{The information needed to recover all bumps}\label{sec:posterior}

The oblivious test requires the controller to distinguish two
games at an index fixed before play. Now give the adversary an
independent hidden bit in every region. If the controller makes few
enough visits to keep its error small under the constant ending,
then every estimate of the whole vector from the prefix has a
substantial chance of error. We will use the policy's responses
to hypothetical continuations to construct such an estimate.

Write $\lambda=\Lambda(T)$, $R_T=T^\rho\lambda^a$ and now let $B$
denote the worst expected error on smooth non-anticipating games.
The parameters $s,\alpha_0,n,m'$ are unchanged.
For $T<(8/d(s))^4$ the first-round
test already gives $c(s)R_T$, since $\lambda\le T$. Otherwise
$T\ge2^{128}$. Suppose for contradiction that $B<d(s)R_T/8$.
Repack as above with
\[
 r_0=(\lambda/T)^{1/(D+6)}/(32s),\qquad
 M'\ge 2^D(T/\lambda)^{D/(D+6)} .
\]
In particular $\log M'\ge16$ and $\lambda\le16\log M'$. Indeed
for $u=\log_2 T\ge128$ one has $\lambda\le u+2\le 2u$ and
$\log_2\lambda\le u/4$. Hence
$\log M'\ge(2+3u/16)\log 2$ and $\log 2>2/3$.

The $M'$ bumps carry independent fair bits $\omega_i$, independent
also of the policy and uniforms. The prefix uses the same channel
with shape
\[
 H_\omega=H_0+\sum_{i=1}^{M'}\omega_i(H_i-H_0).
\]
The supports are disjoint, with derivatives through order two zero
at their joins. The same range, curvature and smoothness bounds hold,
and $(0,0)$ remains a saddle with nonnegative excess in the experiment
that stops with constant fields. With $N_i$ the number of prefix
visits to $A_i$, the stop experiment yields
\begin{equation}\label{eq:visits}
 \mathbb E\sum_i N_i\le1024s^2 B.
\end{equation}
Every continuation below has this same prefix law. The bit vector
and channel uniforms can all be fixed before play.

A visit to one region can affect where the controller goes next.
Nevertheless, conditional on the observed history the bits remain
independent. To see this, let $\mathcal H$ consist of the prefix
action pairs and payments. As a reference experiment, give the
same policy independent uniform payments throughout the prefix
and include its entire independent random tape in the experiment.
For a fixed bit vector the likelihood ratio is
\[
 \prod_{t\le n} p_{H_\omega(Z_t)/8}(W_t'),
\]
where $Z_t$ is the played pair and $W_t'$ the observed payment.
Conditioning successively on the tape and previous payments gives
this product, which depends on the tape only through $\mathcal H$.
Thus the conditional tape law given $\mathcal H$ is independent of
the bits. Moreover each factor either involves just the bit for the
visited support or is common to all bit vectors. The posterior bits
are therefore independent given $\mathcal H$, with log odds
\[
 L_i=\sum_{t\le n:Z_t\in A_i}
 \log\frac{p_{H_i(Z_t)/8}(W_t')}{p_{H_0(Z_t)/8}(W_t')} .
\]
At each visit, conditional on the true bits and the past, the
expected increment in the signed log odds is the relative entropy
in the corresponding direction. The two-sided channel bound and
\eqref{eq:visits} give
\begin{equation}\label{eq:signed}
 \begin{aligned}
 \mathbb E\sum_i (2\omega_i-1)L_i
 &\le 864s^2\alpha_0^2 r_0^4 B\\
 &\le M'\,\frac{864}{1152}s^2\alpha_0^3
         \frac{16^D\lambda}{32^{D+6}s^6}
 \le M'\log M'/1024 .
 \end{aligned}
\end{equation}
Here $d(s)R_T/8=\alpha_0Tr_0^2/1152$. Conditional on the history,
the mean signed log odds for bit $i$ is $L_i\tanh(L_i/2)$. Since
$|v|-v\tanh(v/2)=2|v|/(1+e^{|v|})\le1$, \eqref{eq:signed} gives
$\mathbb E\sum_i |L_i|\le M'+M'\log M'/1024$.

By Markov's inequality and $\log M'\ge16$, with probability at
least $2/3$ this sum is at most $M'\log M'/4$. At least half the
bits then have $|L_i|\le(\log M')/2$. Each such bit has posterior
error probability at least $1/(1+\sqrt{M'})$ even for the better
of the two predictions. Conditional independence bounds the
probability that any given vector estimate based on the history
gets every bit right by
\[
 \left(1-\frac1{1+\sqrt{M'}}\right)^{M'/2}
 \le \exp(-\sqrt{M'}/4)\le1/4 .
\]
Unconditionally, every such estimate makes at least one error
with probability at least $(2/3)(1-1/4)=1/2$.

\subsection{A single adaptive choice of suffix}

A choice of suffix can itself convey information to the
controller. We must therefore predict the total payment it
would make \emph{after} responding to each possible suffix.
For each $i$, consider $m'$ copies of the affine field
$1/2-(n/(48m'))\nabla H_0(z_i)\cdot z$ from the oblivious test.
Let $D_i(\mathcal H)$ be the conditional expected total payment
if this suffix is appended. Integrating the policy against the
conditional tape law from Section~\ref{sec:posterior} gives a
function of the history alone. It remains the conditional expectation
when the true bits are also given. More explicitly, if $\kappa(dr\mid
\mathcal H)$ is this law and $s_i(\mathcal H,r)$ is the total
payment obtained by continuing tape $r$ against suffix $i$, then
\[
 D_i(\mathcal H)=\int s_i(\mathcal H,r)\,\kappa(dr\mid\mathcal H).
\]
For any selector $I$ measurable in the transcript and the bits,
we can multiply the fixed-index identities by $\mathbf 1_{\{I=i\}}$
and sum. This gives $\EE[S_T\mid\mathcal H,\omega]=D_I(\mathcal H)$
in the selected experiment. In particular, the adversary can
make its choice without seeing the controller's tape.

The histories and tapes are standard Borel, so the functions have
measurable representatives. Positivity of the prefix densities and
finiteness of the bit and suffix families give a common set of
full measure for all choices. For each suffix the two possible
comparison values are
\[
 v_i(b')=T/2+\frac n{48}
 [H_0(z_i)-\nabla H_0(z_i)\cdot z_i+b'\alpha_0r_0^2],
 \qquad b'\in\{0,1\}.
\]
For fixed bits, replacing the prefix by its mean gives the value
$v_i(\omega_i)$, since stationarity and disjointness put a saddle
at $z_i$. We need this replacement to remain valid after choosing
the suffix from the data. For each realization, $0\le H_\omega\le2$
bounds the benchmark error for \emph{all} suffixes by the same two
absolute sums of uniforms displayed after \eqref{eq:information}.
Their sum has expectation at most $\sqrt T$, so we may choose the
index before taking expectations.

The adversary decodes bit $i$ by whichever of $v_i(0),v_i(1)$
is closer to $D_i(\mathcal H)$, breaking ties toward zero. It
chooses the first incorrectly decoded index $I$, or index one if
all are correct, and commits to that suffix. The predictions use
only the history and the known policy. The selection also uses the
bits fixed before play. Given the history and bits, $I$ is fixed
and the expected payment is $D_I(\mathcal H)$. Conditional Jensen
and the uniform benchmark bound give
\[
 \begin{aligned}
 B&\ge \mathbb E|S_T-V_T|\\
 &\ge \mathbb E|D_I(\mathcal H)-v_I(\omega_I)|-\sqrt T\\
 &\ge \tfrac14\,n\alpha_0r_0^2/48-\sqrt T
 \ge d(s)R_T/8 .
 \end{aligned}
\]
Indeed, with probability at least $1/2$ the selected prediction
is wrong and costs at least half the value separation. Also
$\sqrt T\le d(s)R_T/8$. This contradicts the assumed bound on
$B$. Fixing the bits and uniforms expresses the test as a mixture
of deterministic non-anticipating rules. Once the prefix fields
are fixed, even the payments can be reconstructed from the action
pairs. Each rule uses smooth fields and makes only one decision
after the prefix. This proves the lower bounds of Theorem~\ref{thm:main}.

We can improve the dependence on dimension by using a sign test
on every round in the short-horizon case. In John coordinates,
rescale a linear row coordinate affinely to $u(x)\in[-1,1]$ with
both endpoints attained. Its gradient has norm
at most one since the body contains a unit ball. Independent fair
signs $\epsilon_t$ in $(1+\epsilon_t u(x))/2$ give mean payment
$T/2$ and aggregate value $T/2-|\sum_t\epsilon_t|/2$.
For $Z=\sum_t\epsilon_t$, H\"older's inequality gives
$\EE|Z|\ge(\EE Z^2)^{3/2}/(\EE Z^4)^{1/2}\ge\sqrt{T/3}$.
Thus smooth oblivious games already force $\sqrt{T/12}$.
For either target $R=T^\rho$ or $R=R_T$, the corresponding bump
proof above needs only $T\ge2^{128}$ and $\sqrt T\le d(s)R/8$.
Otherwise $R\le 2^{64}\sqrt T$ or $d(s)R<8\sqrt T$, so the sign
test suffices. Together these estimates give a coefficient
$c_*s^{-4}$ in both lower bounds, which also implies the stated
$s^{-17}$ dependence.

The experiment also admits a nonsmooth form on balls. Adding
$(-x_1)_+/4$ to every prefix shape, including the null, preserves
convexity, the range bound of two and the nonnegative excess at
the common saddle. The fold vanishes near the packed centers, so
the shape differences, tangents there and both tests are unchanged.
Every prefix multiplier is positive almost surely.

\subsection{What a fixed continuation costs on this family}\label{sec:announced}

Does the logarithm come from the number of regions alone, or
from the adversary's freedom to choose among them after seeing
the payments? To separate these effects on unit balls, suppose
the controller knows $T\ge2$, the centers and the radius $r_0$.
In the smooth experiment the adversary fixes the bits and arbitrary
$u_t\in[0,1]$ before play. With $g_t=u_t(1-u_t)/8$, the payments are
\[
 f_t(z)=
 \begin{cases}
 u_t+g_t H_\omega(z),&t\le n,\\
 1/2+(n/m')\ell(z),&t>n,
 \end{cases}
\]
where $\ell$ is zero or $z\mapsto-\nabla H_0(z_i)\cdot z/48$
for some $1\le i\le M'$.
If $\ell$ too is fixed before play, the controller can attain
$O_D(T^\rho)$ expected error uniformly over these experiments.
Our policy estimates at most one bump height. It decides which
bump, if any, to use without consulting any of the samples at
the centers. This is what saves the logarithm.

Write $u,g$ for the prefix averages of $u_t,g_t$. A uniform
random permutation of the prefix times allocates disjoint groups
of $k=\lceil T^{2a}\rceil$ plays to the origin and to each center.
When $r_0\le T^{-1/(D+6)}$ we omit the center groups, since dropping
all bumps then changes $gH_\omega$ by $O(T^{-a})$ in supremum norm.
Otherwise disjointness gives $M'=O_D(r_0^{-D})$. The allocation
is $O_D(T^\rho)$ in either case since $2a+D/(D+6)=\rho$.
If it exceeds $n$, the trivial bound suffices. All unallocated
prefix plays use the origin.

The designated origin group reveals $u_t$ and hence $g_t$ on its
sample. The sample means $\hat u,\hat g$ have expected absolute
errors $O(k^{-1/2})$ by sampling without replacement.
One suffix play identifies $\ell$ exactly, since a point outside
finitely many proper hyperplanes separates the distinct forms.
For $G=\hat g H_0+\ell$ let $w$ be its least-norm saddle.
This is a measurable function of $\hat g,\ell$. Indeed, minimizing
the continuous convex gap $\max_v G(x,v)-\min_u G(u,y)$ plus
$\|z\|^2/j$ gives unique continuous choices converging to $w$
as $j\to\infty$, by compactness.

If $\hat g=0$ or $w$ lies outside all open supports, the base
value is unchanged by adding the bumps, by the first-order saddle
conditions. Otherwise $w\in A_j$ for one $j$, and only bump $j$
can affect the value. Indeed the base saddle is unique in this
case. The operator $(\nabla_x,-\nabla_y)$ applied to the base game
is monotone with positive definite symmetric derivative near $w$.
Integrating along the segment to another saddle would give strict
monotonicity between the two, contradicting their variational
inequalities. A saddle after adding only bump $j$ must stay in
$A_j$, since elsewhere it would also be a base saddle. Inside
$A_j$ all other bumps and their gradients vanish.

When centers are sampled and this last case occurs, let $\bar f_j$
be the sample mean at $z_j$. We estimate the height
$\hat g\alpha_0 r_0^2\omega_j$ by projecting
\[
 \bar f_j-\hat u-\hat g H_0(z_j)
 \quad\text{onto}\quad [0,\hat g\alpha_0 r_0^2].
\]
Here the timing of the choice of continuation matters. Conditional
on the designated origin times, the index $j$ is fixed and its
group is uniform among the remaining times. Its mean thus differs
from $u+gH_\omega(z_j)$ in conditional expected absolute value by
$O(k^{-1/2}+k/n)$, including removal of the origin group.
Projection cannot increase the error, and the pilot means add
at most $|\hat u-u|+2|\hat g-g|$. Since $k/n=O(T^{-a})$,
the expected height error, counting zero off this branch, is
$O(T^{-a})$. Interpolating between zero and full height preserves
convexity and concavity. Let $\hat v$ be the value of $G$ with
this estimated bump added, or of $G$ alone when no bump is used.
By value stability its expected error relative to $v(gH_\omega+\ell)$
is $O(T^{-a})$, including replacement of $g$ by $\hat g$.

The estimated game without $\ell$ has value zero, so
$\min\ell\le\hat v\le\max\ell$. Interpolating between extrema
gives a point with $\ell(z)=\hat v$ for the remaining suffix plays.
The target is
$nu+m'/2+n v(gH_\omega+\ell)$, and prefix payments differ from
$nu$ by at most the number of allocated plays. Allowing one unit
for identification proves the bound.

The two lower bounds use packings chosen independently of the
policy, at their respective radii. Taking the worst case over
announced packings, we therefore obtain, for fixed $D$ and large
$T$, orders $T^\rho$ for a fixed continuation and $R_T$ for one
adaptive choice. In the latter case the choice may depend on the
samples at the centers, so the selected group need no longer be
conditionally uniform. The comparison uses exact payments and is
confined to this family. It gives no operation count and leaves
the general oblivious rate open.

\subsection{Adapting to a common saddle on balls}\label{sec:adapt}

If a common saddle is promised, Theorem~\ref{thm:dynamic} gives
the zero-budget guarantee after rescaling the balls if necessary.
Without the promise, the controller must prepare for a linear
continuation even on a sequence that ends with constants. We can
use the preceding tests to quantify the resulting exploration
cost on games that happen to share a saddle.

Suppose a policy has worst expected $N_T$ at most $B$ on all
deterministic oblivious smooth games on unit balls. For large $T$
and $B=o(T)$, we choose
\[
 r_0^2=\frac{1152(B+\sqrt T)}{\alpha_0 T}
\]
in the oblivious construction. Since $n\ge T/3$, this makes
$\Delta\ge8(B+\sqrt T)$. Equation~\eqref{eq:testing} forces total
variation at least $3/4$. By \eqref{eq:information},
\[
 B_{\mathrm{stop}}\ge
 \frac{9}{16\cdot864\alpha_0^2\,16^D}\,r_0^{-(D+4)} .
\]
All stop realizations have the common saddle $(0,0)$. In particular
if $B=O_D(T^\rho\log^b(eT))$ for a fixed $b\ge0$, some common-saddle
sequence forces order at least
$T^\rho/\log^{b(D+4)/2}(eT)$ up to a dimension-dependent constant,
since $(1-\rho)(D+4)/2=\rho$.

\section{What private players can achieve}\label{sec:private}

The joint controller in Section~\ref{sec:play} knows which pair
of actions produced each payment. With private observations an
adversary can simulate one player and produce the same stream
of payments in two games whose aggregate values differ by order
$T$. This gives the private lower bound in Theorem~\ref{thm:private}.
We then use the same continuations to isolate the cost of an
external-regret guarantee.

\subsection{A virtual opponent and the role of shared randomness}

The players may use any signals they can encode in past payments.
The coupling relies only on the independence of the two private
tapes, conditional on the advance public signal if one is present.

Rescaling a nonconstant linear functional between its extrema on
each body gives affine coordinates $x,y$ mapping the respective
bodies onto $[-1,1]$. Let $n=\lfloor T/2\rfloor$, $m'=T-n$.
For a sign $\sigma$ kept hidden during the prefix, game A has fields
\[
 f_i(x,y)=(1+xy)/2\quad(i\le n),\qquad
 f_i(x,y)=(1-\sigma x)/2\quad(i>n).
\]
Its aggregate value is $T/2+(n-m')/2$, since $x=\sigma$
minimizes $n|x|-m'\sigma x$.

In game B the adversary privately runs a copy of the column policy
with a preselected tape. It feeds the copy its own simulated actions
and the actual past common payments. Before round $i\le n$ it
computes the next virtual coordinate $y_i'$ and commits to
$(1+x y_i')/2$, independent of the real column. The suffix is
unchanged. This adversary uses only past scalar observations and
the tape fixed before play. It is non-anticipating.

We couple the two games conditional on the public signal. The
row uses the same tape in both games. The actual column tape in A
drives the virtual column in B, while an independent draw from the
conditional column law drives the real column in B. Conditional
independence of the original tapes gives the required marginals.

Inductively, the row takes the same action in both games and the
virtual column in B follows the actual column in A. The next
payment is therefore the same in both games, regardless of what
the real column in B does.

In B the realized value is
$T/2+(\sigma\sum_{i\le n} y_i'-m')/2$, since $m'\ge n$.
The common terminal payment therefore satisfies
\[
 |S_T-V_T^{\mathrm{A}}|+|S_T-V_T^{\mathrm{B}}|
 \ge (n-\sigma\sum_{i\le n}y_i')/2 .
\]
Averaging over a fair sign independent of the prefix gives $n/2$
on the right, so one experiment has expected error at least $n/4$.
With a public signal the conditional column law is a measurable
kernel on a standard Borel space. It can be sampled by a measurable
function of the signal and an independent uniform. Averaging over
the sign and this auxiliary uniform gives the same lower bound on
the supremum over deterministic rules. Fixing the uniform still
allows a response to the public signal and past payments, so game B
is generally adaptive. At $T=1$ the fair-sign test on the rescaled
coordinate gives at least $1/2$. The universal upper bound $T$
completes the linear-order classification.

To implement the joint policy, the players need to agree on
which table and label, if any, to update. A single shared uniform
draw hidden until the field is fixed suffices. They reserve an
interval of length $h_H$ for each active table $H$ and the remainder
of $[0,1]$ for exploitation. Unless a table has stopped, they
divide its interval into pieces of length $h_H n_w^2/M_i$ for its
labels. The label and the common payment let the players maintain
identical tables, so both know the mode, the reset times and the
frozen action. Each draws its own noise coordinates independently,
and only the moving player needs its score and projection. This
reproduces the joint law of Section~\ref{sec:play} without an
exchange of actions or noise vectors. The lower bound of
Section~\ref{sec:lower} applies as well. A schedule known in
advance to the adversary cannot supply this fresh randomness.

\subsection{The cost of one external-regret guarantee}\label{sec:incentive}

Even players who coordinate all their actions face a conflict
between tracking the aggregate value and keeping one player's
external regret small. On a realized play the row's external regret is
$S_T-\inf_x\sum_{t\le T} f_t(x,Y_t)$. The column's is
$\sup_y\sum_{t\le T}f_t(X_t,y)-S_T$. Each may be negative.

A one-sided bound already follows from the two sequences in the
supplementary proof of Rivera Cardoso et al.~\cite[Theorem~1]{cardoso}.
For $T=2n$, center the two mixed coordinates on $[-1,1]$ and
rescale payments to $[0,1]$. The bilinear prefix is followed by
a continuation that is either constant or linear in the column.
If $X$ is the prefix sum of row coordinates, the two gaps between the
best fixed column return and the aggregate value are $|X|/2$ and
$|X+n|/2$. They sum to at least $n/2$ for every $X$. On either
sequence the gap is bounded above by absolute value error plus column
regret. The prefix law is common. Hence an expected column regret bound
$R$ on both sequences forces expected error at least $n/4-R$ on one.

Using opposite extreme continuations doubles the constant. In game A
put $Y=\sum_{i\le n}Y_i$, using the scalar column coordinates. Since
$m'\ge n$, the best constant row pays
\[
 B_x=\min_{-1\le x\le1}\{T/2+x(Y-m'\sigma)/2\}
     =T/2+(\sigma Y-m')/2 .
\]
Consequently
\[
 |S_T-V_T|+(S_T-B_x)\ge V_T-B_x=(n-\sigma Y)/2 .
\]
The prefix has the same law under both signs, so their average
gives $n/2$ on the right. An expected row regret bound $R$ on
each sequence thus forces expected absolute error at least $n/2-R$
on one, even for a joint policy. Transposing and complementing
gives the column claim of Theorem~\ref{thm:private}.

For $T=2n$ with even $n>0$ this tradeoff is attained on the pair
for every $0\le R\le n/2$. Balanced prefix signs $y_i$ with
$x_i=-(1-2R/n)y_i$, followed by $x_i=0$ on the suffix, give
$S_T=R+m'/2$, $B_x=m'/2$ and $V_T=n$.

The opening example also gives the largest possible discrepancy
for stagewise minimization of scalar affine losses. Interleave
the two fields of Section~\ref{sec:intro} in opposite pairs and
pad with a constant $1/2$ if needed. Minimizing at each stage
gives discrepancy $n$. For any scalar affine sequence $a_t+b_t x$
in the same range, the aggregate minimum exceeds the sum of minima by
$\sum_t|b_t|-|\sum_t b_t|$. It is twice the smaller total magnitude
of slopes of either sign, at most $n$ since $|b_t|\le1/2$. Playing
zero instead achieves exact tracking on the alternating example.

\subsection{An oblivious sequence with a continuous prefix payment}

When the sequence is fixed in advance, the payments themselves
can sometimes supply the players with a shared seed. Suppose both
players know both bodies and sample independently across players
and rounds for a prescribed $b<T$ rounds. We impose one additional
condition on the sequence and sampling laws. At least one centered
payment $Z_t=2f_t(X_t,Y_t)-1$ must have a density on $[-1,1]$ of
total variation at most a known $W$. The players need not know
which round has this property.

Let $M\ge T(1+W)$ be an integer. The fractional part of $MZ_t$
for that round has density
\[
 \frac1M\sum_{j=-M}^{M-1}p((j+u)/M),\qquad 0<u<1,
\]
where $p$ is the density of $Z_t$. Its distance from one is at most
$W/M$ almost everywhere, by summing the oscillations over the
intervals in this Riemann sum. Adding the other independent terms
modulo one preserves the bound. Both players can thus use the
fractional part of $M\sum_{t\le b} Z_t$ as a common seed. For a
uniform seed, splitting its binary digits supplies independent
uniform draws for the whole remaining joint policy. The fixed tail
and the bound $T-b$ on its error imply a cost at most $TW/M\le1$
for using the actual seed. The prefix costs at most $b$ more by
monotonicity and translation of the value. This gives the joint
tail bound plus $b+1$ without initial shared coins.

\section{Testing a convex minimum from one observation}\label{sec:probes}

The private lower bound concerns the value of the sum. To track
the sum of stage values, each player can test whether the minimum
of its own loss lies well below the predicted minimum. The
difficulty is that the path used for comparison may be chosen
only after play. We develop a finite-horizon test for signed
losses in $[-1,1]$ that allows this later choice. We will also
use it on the two regularized slices in Appendix~\ref{sec:quadratic}.

\subsection{Rounding a sublevel set}

We want to sample near the predicted minimum, where sampling
itself costs little. Without a slope bound we cannot specify a
Euclidean radius in advance. Instead we take a sublevel set and
round it by an affine change of coordinates. Here, in
Section~\ref{sec:path} and in Appendix~\ref{sec:quadratic}, the
constants are local and independent of \eqref{eq:parameters}.

Set $R=2(D+1)^2$. Any full-dimensional compact convex set in
dimension $d\le D$ has a maximum-volume inscribed simplex, by
compactness and nonempty interior.
In its barycentric coordinates every point of the set has $|\lambda_j|\le1$,
since replacing vertex $j$ multiplies the absolute volume by $|\lambda_j|$.
In the Euclidean hyperplane $\sum u_j=0$ use coordinates
$u_j=(d+1)\lambda_j-1$. The simplex contains the centered unit ball and the
whole set lies in the ball of radius $(d+2)\sqrt{d+1}\le R$.
An orthonormal frame identifies the hyperplane with $\RR^d$.
For aggregate results we normalize the two bodies separately.
Reparametrization preserves both values and feedback.

An $a$-separated subset of a ball of radius $b$ has cardinality
at most $(1+2b/a)^d$ by packing disjoint open balls of radius $a/2$.
Taking a maximal such set within any subset gives a net of mesh $a$
with centers in that subset.

Write $B$ for a unit ball of the appropriate dimension. Define
\[
 B_0=16(D+1)R,\quad C_0=1024(D+1)^3R,\quad C_1=32B_0 C_0.
\]
\begin{lemma}[Detecting a drop]\label{lem:drop}
Let $g$ be continuous convex on a full-dimensional compact convex set $C$ in
dimension $1\le d\le D$, $m_g=\min_C g$, and $H>0$. There is a probability
law $\mu(g,H)$ supported on $L=\{g\le m_g+H\}$ such that for every continuous
convex $h$ on $C$,
\begin{equation}\label{eq:detect}
 m_g-\min_C h\ge B_0 H
 \quad\Longrightarrow\quad
 \int |h-g|\,d\mu(g,H)\ge H/C_0.
\end{equation}
The functions need no uniform range bound. In particular a common known quadratic can be included in both.
\end{lemma}

\begin{proof}
A nearby drop is visible at the vertices or the center of a
simplex. A distant drop forces a discrepancy either inside the
sublevel set or where a segment toward the drop leaves it.
Because the sampling law must be chosen before we know $h$, we
need to sample the boundary without knowing the direction of
that segment.

By continuity and full dimensionality, $L$ has interior even
when $g$ attains its minimum on the boundary. Rounding $L$ itself
as above gives coordinates with
$B\subset\text{simplex}\subset L\subset RB$ and center $0$.
For a minimizer $v$ of $g$, we mix three laws equally.
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item Uniform on 0 and the $d+1$ simplex vertices.
\item The law of $w=(1-\beta)U+\beta v$, with $U$ uniform by volume on $L$ and $\beta=1/(2d)$.
\item Cone measure on $\partial L$, obtained by continuing the ray from 0
through a uniform volume point up to the boundary.
\end{enumerate}
The mixture is mapped back to the original coordinates. To verify
its guarantee, work in the simplex coordinates and suppose
$h(z)\le m_g-B_0H$. First suppose $\|z\|\le4(D+1)R$. If any
vertex has $h>m_g+2H$, its discrepancy is at least $H$. Otherwise
$h\le m_g+2H$ throughout the simplex by convexity. For $z\ne0$,
the center is a convex combination of $z$ and the simplex point
$-z/\|z\|$ with weight $1/(1+\|z\|)$ on $z$. Hence
$h(0)\le m_g-H$, also immediate for $z=0$. The first law thus
proves \eqref{eq:detect} in the near case.

Now suppose $\|z\|>4(D+1)R$. The second law has density at most
twice the uniform density on $L$, since $(1-\beta)^d\ge1/2$, and
$g(w)\le m_g+(1-\beta)H$. If half its mass has
$|h(w)-g(w)|\ge\beta H/2$, its integral is at least $\beta H/4$.
Otherwise, with probability at least $1/2$,
$h(w)\le m_g+(1-\beta/2)H$. From each such interior $w$ the
segment toward $z$ exits $L$ at a point $b$ with $g(b)=m_g+H$,
since $z\in C\setminus L$ and the segment stays in $C$. By
convexity $h(b)\le m_g+(1-\beta/2)H$.

The exit point is informative, but its law depends on the unknown
$z$. We replace this law by cone measure by comparing the volumes
of two pyramids. For uniform volume starting points, the integral
of any nonnegative continuous function of the exit point is at
most $8dR$ times its cone-measure integral.
First consider a polytope between $B$ and $R'B$, with
$\|z\|>4(D+1)R'$. For an area element on a visible facet,
its pyramid to 0 has volume equal to area times the
perpendicular height divided by $d$, with height at least one. In the pyramid
to $z$ the height is at most $\|z\|+R'$. Possible starting points are on the
continuation behind that facet, $b+t(b-z)$, with $0\le t\le 2R'/(\|z\|-R')$.
The volume factor relative to the pyramid to $z$ is at most
$(1+2R'/(\|z\|-R'))^d-1$.
Since $2dR'/(\|z\|-R')\le 1/2$, this factor is at most $4dR'/(\|z\|-R')$.
Multiplying by the height ratio gives at most $8dR'$. The same calculation in
dimension one uses endpoints with unit counting measure.

To pass to $L$, intersect supporting halfspaces with normals from increasing
finite nets on the sphere, including the coordinate directions. These bounded
outer polytopes decrease to $L$. A point outside $L$ is strictly separated by
the direction from its closest point, and thus by a nearby net direction. By
compactness their outer radii can be bounded by $R'\downarrow R$. The strict
cutoff holds for all sufficiently close polytopes. For each interior starting
point the two ray endpoints converge by nestedness. Boundary volume is zero
since $(1-a)L$ lies in the interior for $0<a<1$ and has volume tending to
that of $L$. Bounded convergence gives the integral inequality (extend a
continuous test on $L$ by composing with nearest-point projection, which is
continuous by uniqueness and compactness). Facet edges in the polytope
calculation contribute zero volume, as do tangential rays.

For the test function $|h-g|$, the contraction of the starting
law costs a factor at most two. The cone-measure integral in the
far case is therefore at least $\beta H/(64dR)$ unless the second
law already gives $\beta H/4$. The stated $C_0$ covers the mixture
and both cases, proving \eqref{eq:detect}.
\end{proof}

\subsection{Removing a prior over adversaries}\label{sec:conditioning}

The test in Lemma~\ref{lem:drop} requires a prediction $g$.
Given a prior on adversaries, we can take the conditional mean.
If the guarantee is uniform in the prior, finite minimax and
compactness give a single policy that needs no prior.

For this argument the learner uses a fixed finite action set
and scalar bins of error at most $\delta$ in $[-1,1]$.
Performance is measured on actual payments. A pure learner is
a finite table indexed by past actions and bins. A deterministic
adversary is a tree indexed by past actions, since all previous
fields and exact payments can be reconstructed along each branch.

Suppose that against each finite prior on these trees some learner has
expected loss at most $U$. For a fixed finite set of trees, finite
minimax gives a mixture of learner tables attaining $U$ against all of
them. Indeed, fresh decisions at each observable history can be drawn
in advance. The closed constraint sets in the compact simplex of table
mixtures have the finite intersection property. One mixture therefore
works against every tree.

To implement this mixture, draw afresh from the conditional
action law at each observable history. Against a deterministic tree
all tables consistent with the past actions there give the same
feedback. The conditional weights are therefore the original
weights restricted to those tables and normalized. The resulting
behavioral policy reproduces the mixture against each tree.

Drawing afresh also lets us handle an adversary who sees past
draws. Once the action is observed, the environment can simulate
the draw by sampling uniformly from the interval that produced
that action. The next action kernel uses only the observed history
and fresh randomness, so induction gives the same joint law of
actions and fields. Fixing the simulator and environment randomness
leaves a deterministic tree. All criteria below depend only on
the actions and fields.

\subsection{A terminal comparison chosen after play}

For a fixed prior let $\mathcal H_{t-1}$ be the learner's history,
$F_t$ the current random function on the action set or its
continuous domain, $g_t=\mathbb E[F_t\mid\mathcal H_{t-1}]$, and $q_t$ the
distribution of the fresh action $A_t$ given that history. Write $Y_t(a)$ for
the binned scalar at $a$ and $b_t(a)=\mathbb E[Y_t(a)\mid\mathcal H_{t-1}]$.
The learner sees only $Y_t(A_t)$. The representatives are in
$[-1,1]$, with $|Y_t(a)-F_t(a)|\le\delta$. Here $\delta$ is
the bin error alone and may be smaller than the scale of a
geometric test. With a finite prior, the tree, action history
and terminal index together form a finite experiment, even if
the policy uses continuous random draws.

The next lemma compares the learner's prediction with the
conditional mean it would obtain if it also knew the terminal
index. That index may depend on the very observations used to
make the comparison.

\begin{lemma}\label{lem:feedback}
Let $I$ be any terminal index with at most $M_0$ possible values, which may
depend on the latent games, queries and all later responses. Put
$h_{t,i}=\mathbb E[F_t\mid\mathcal H_{t-1},I=i]$,
using $g_t$ on null events. For each fixed $i$, a test law $\mu_{t,i}$ on the
finite actions may be chosen predictably from the history, including using
$h_{t,i}$ in the analysis. Allow the zero measure for an inactive test.
Suppose the predictable domination constants satisfy
\[
 \mu_{t,i}\le B_{t,i} q_t,\quad 0\le B_{t,i}\le B_*,\quad B_*\ge1.
\]
Then for $0<\lambda\le 1/(4B_*)$,
\begin{equation}\label{eq:feedback}
 \mathbb E\sum_t\int|h_{t,I}-g_t|\,d\mu_{t,I}
 \le 2\delta T+\frac{2\log M_0}{\lambda}
                   +8\lambda\,\mathbb E\sum_t B_{t,I}.
\end{equation}
\end{lemma}

\begin{proof}
Conditioning on the terminal index can change the law of the
action we are about to sample. We first fix an index and split
the comparison into two martingale sums. One uses the observed
history, the other a history that also reveals the current
function. For fixed $i$, put
$\sigma(a)=\operatorname{sign}(h_{t,i}(a)-g_t(a))$ at the current
history and define
\[
 \begin{aligned}
 Z_{t,i}&=\frac{\mu_{t,i}(A_t)}{q_t(A_t)}\sigma(A_t)
                   [Y_t(A_t)-b_t(A_t)],\\
 D_{t,i}&=\sum_a\mu_{t,i}(a)\sigma(a)[Y_t(a)-b_t(a)] .
 \end{aligned}
\]
The weight ratio is zero when its denominator vanishes. For fixed
$i$ the weights, signs and $B_{t,i}$ are predictable from the
observed past, even if evaluating them requires the prior and the
continuation strategy. The common bound $B_*$ is deterministic.
The fresh action is conditionally independent of the current
function given the observed history. Thus $b_t$ centers the
binned observation at each action and $Z_{t,i}$ is a martingale
difference in that history.

In the enlarged history the adversary policy and current function
are known before the private draw. Averaging $Z_{t,i}$ over that
draw gives $D_{t,i}$, so $D_{t,i}-Z_{t,i}$ is a martingale
difference there. Each difference has magnitude at most $4B_*$ and conditional
second moment at most $4B_{t,i}$, by $\sum\mu^2/q\le B_{t,i}$.

For either difference $W_{t,i}$, the inequality $e^u\le1+u+u^2$
for $|u|\le1$ and successive conditioning give
$\mathbb E\exp(\lambda\sum_t W_{t,i}-4\lambda^2\sum_t B_{t,i})\le1$.
The exponential at the selected index is bounded by the sum over
all fixed indices. Applying Jensen's inequality to the logarithm
therefore gives
\[
 \EE\sum_t W_{t,I}
 \le \frac{\log M_0}{\lambda}+4\lambda\,\EE\sum_t B_{t,I}.
\]
Adding the bounds for the two differences controls
$\mathbb E\sum_t D_{t,I}$. Only now do we condition on
$\mathcal H_{t-1},I=i$. The mean of $D_{t,i}$ then differs from
$\int|h_{t,i}-g_t|\,d\mu_{t,i}$ by at most $2\delta$ from binning.
This proves \eqref{eq:feedback}. The tests enter only the proof.
The learner samples from the single law $q_t$.
\end{proof}

For the payments themselves we also need the centering bound
\begin{equation}\label{eq:paymean}
 \mathbb E\left|\sum_t\left[F_t(A_t)-\int g_t\,dq_t\right]\right|
 \le 2\delta T+\sqrt T.
\end{equation}
Replacing observations and means by their binned counterparts
costs at most $2\delta T$. The remaining differences are orthogonal
with conditional variance at most one, giving the $\sqrt T$ term.

\section{Saddle paths and the two value benchmarks}\label{sec:path}

The saddle inequalities assign one side of the payment error
to each player. It therefore suffices to control the positive
part of each player's regret against a moving comparator.
Lemma~\ref{lem:feedback} allows us to choose that comparator
in hindsight at a cost logarithmic in the number of choices.
To use it for Theorem~\ref{thm:dynamic}, we first approximate
the continuum of paths of bounded length by a finite family.

\subsection{Approximating all comparator paths}

We begin with one learner on a body $K$ of dimension $d$,
translated to put $rB\subset K\subset B$. We use the constants of
Section~\ref{sec:probes} with $d$ in place of $D$ and let $C$ denote
a numerical constant that may vary from line to line. For a
non-anticipating sequence of convex losses $F_t:K\to[-1,1]$,
the criterion is the expectation of
\[
 \left(\sup_{\sum_{t>1}\|z_t-z_{t-1}\|\le P}
           \sum_t [F_t(A_t)-F_t(z_t)]\right)_+ .
\]
To see that the supremum is measurable, contract the path
slightly toward zero. This increases the comparator loss by
arbitrarily little, puts every point in the interior and leaves
slack in the length constraint when $P>0$. By continuity we can
then restrict the supremum to rational paths. For $P=0$ we use
constant interior rational paths.

For $0<\delta\le1/8$, the affine coordinates of
Section~\ref{sec:probes} keep $\log(1/r)$ out of the net size.
Applying the map to two opposite points of $rB$ bounds the norm
of its linear part by $R/r$. Thus the new variation is at most
$P'=RP/r$, and the rounded body contains $B$ and lies in $RB$.
We use a net of mesh $\delta/4$ there and shrink each representative
$u$ to $(1-\delta)u$.

We partition a path greedily. A new segment starts as soon as
the distance traveled since the current start would exceed
$\delta/4$. There are at most $1+4P'/\delta$ segments because we
count each crossing step only once. On each segment we use the
shrunken representative of its initial point. For every path
point $z$ on that segment, $\|u-z\|\le\delta/2$, and
\[
 (1-\delta)u=(1-\delta)z+\delta\,[(1-\delta)(u-z)/\delta].
\]
The bracket belongs to $B$, so convexity bounds the excess loss of
the representative over $z$ by $2\delta$. This one-sided comparison
permits a mesh linear in $\delta$ even near a steep boundary.

The finite family of piecewise constant representative paths, with
a dummy index added for zero excess, has size $M_0$ satisfying
\begin{equation}\label{eq:paths}
 \log M_0\le C(1+P'/\delta)\,[\log(eT)+d\log(1+8R/\delta)] .
\end{equation}
A start time and a net point specify each segment, and there are
at most $T$ segments.

\subsection{Testing several scales with one action}

By Section~\ref{sec:conditioning} we may fix a finite prior.
The drop test can magnify observation errors by $C_1$, so we
use finer precision for observations than for paths. This costs
little because only the comparator count enters the entropy bound.
On the shrunken domain $(1-\delta)K$ in the new coordinates
we use bins of error at most $\epsilon=\delta/C_1$ and an action
mesh of width $\epsilon\delta/8$. The included ball $B$ gives
margin $\delta$, so secants show that each loss is
$2/\delta$-Lipschitz there. Rounding an evaluation costs at most
$\epsilon$.

Let $m_t=\min g_t$ there. A large drop is easier to detect, so
the learner samples the corresponding test less often. For scales
$s=\delta,2\delta,4\delta,\ldots\le2$ it assigns probability
$\delta/(2s)$ to the law from Lemma~\ref{lem:drop} for $g_t$ with
$H=s/(16B_0)$, rounding each draw to a closest net point. These
probabilities sum to at most one. The remaining mass goes to a
rounded minimizer of $g_t$. Each scale contributes at most
$\delta/(32B_0)$ to the expected excess before rounding, so
\begin{equation}\label{eq:allocation}
 \int g_t\,dq_t-m_t\le C\delta\log(e/\delta).
\end{equation}

Let $I$ select the finite path $z^i$ of largest excess $\sum_t
[F_t(A_t)-F_t(z_t^i)]$, using the dummy for a nonpositive maximum. Put
$u_{t,i}=(m_t-h_{t,i}(z_t^i))_+$ and set this to zero for the dummy. By
\eqref{eq:paymean}, \eqref{eq:allocation} and conditioning on the observed
past and the selected index, the expected positive maximum is at most
\begin{equation}\label{eq:positive}
 \sqrt T+2\delta T+C\delta T\log(e/\delta)+
                 U,\qquad U=\mathbb E\sum_t u_{t,I}.
\end{equation}
Choosing the dummy for a nonpositive maximum multiplies the common
sum of payment deviations from the predicted means by the indicator
of a positive maximum. Its absolute value is therefore bounded by
that of the whole sum. For a real path we can then average the
comparator term conditional on the history and index.

To bound $U$, we may now choose a test separately for each
path in the analysis. For $u_{t,i}<16\delta$ we use the zero
measure. Otherwise the largest listed scale $s\le u_{t,i}$
satisfies $s>u_{t,i}/2$. The conditional alternative has minimum
at most $m_t-u_{t,i}$, so for the rounded test at that scale
\eqref{eq:detect} gives
\[
 u_{t,i}\le16\delta+C_1\left(2\epsilon+
                      \int|h_{t,i}-g_t|\,d\mu_{t,i}\right).
\]
The sampling probability at this scale gives
$B_{t,i}=2s/\delta\le 2u_{t,i}/\delta$ for an active test and
zero otherwise. Substituting $B_*=4/\delta$ and
$\lambda=\delta/(64C_1)$ in \eqref{eq:feedback}, with bin error
$\epsilon$, yields
\[
 U\le20\delta T+128 C_1^2(\log M_0)/\delta+U/4.
\]
The allocation across scales has made the variance term
proportional to $U$ itself. We can therefore absorb it on the
left before substituting into \eqref{eq:positive}.

Finite minimax applied to the positive maximum over the finite
family removes the prior. Approximating the paths adds at most
$2\delta T$ for every realization. To balance the two contributions
from \eqref{eq:paths}, put $b=d+1$ and choose
\[
 \delta=\max\{b^9 T^{-1/2},\, b^6(P'/T)^{1/3}\}.
\]
When $\delta\le1/8$, the bracket in \eqref{eq:paths} is at most
$Cb^2\log(eT)$ since $\delta\ge T^{-1/2}$ and $R=2b^2$.
As $C_1=O(b^8)$, the entropy term is at most
\[
 C b^{18}\log(eT)\left(\frac1\delta+\frac{P'}{\delta^2}\right)
 \le 2C\delta T\log(eT).
\]
The two inequalities $\delta^2 T\ge b^{18}$ and
$\delta^3 T\ge b^{18}P'$ pay for the initial point and subsequent
motion, respectively. For $\delta>1/8$ the trivial bound $2T$
is already at most $16\delta T$. In either case, substituting
$P'=RP/r$ in the resulting bound gives
\[
 C\log(eT)\big[b^9\sqrt T+b^{20/3}T^{2/3}(P/r)^{1/3}\big].
\]
This improves the dimension factor in Theorem~\ref{thm:dynamic}.
Each learner uses only its own dimension. The finite minimax
argument gives no bound on the work needed to find the policy
table.

\subsection{From two one-sided bounds to absolute error}

The row and column apply their single-player strategies
independently to $F^x_t(\cdot)=f_t(\cdot,y_t)$ and
$F^y_t(\cdot)=-f_t(x_t,\cdot)$, respectively, where $(x_t,y_t)$
are the actual plays. To analyze either player we may sample the
opponent's action first, by conditional independence given the
past. Thus the opponent and adversary together form a valid
non-anticipating environment even if they see more of the past
than the learner. The saddle inequalities give
\[
 \begin{aligned}
 S_T-\sum_t v(f_t)&\le\sum_t[f_t(x_t,y_t)-f_t(x_t^*,y_t)],\\
 \sum_t v(f_t)-S_T&\le\sum_t[f_t(x_t,y_t^*)-f_t(x_t,y_t)] .
 \end{aligned}
\]
The sum of the two positive parts bounds the absolute error.
Each comparison path has length at most $P$, and each bound holds
simultaneously for all such paths. The column obtains its loss by
negating the payment. This proves the upper bound in
Theorem~\ref{thm:dynamic}, including the cap $T$ from the original
range $[0,1]$.

\subsection{Moving minima on balls}\label{sec:blocks}

To match the time and variation powers, we hide a new minimizer
in each block. Its distance from zero must be small enough to
respect the path budget, yet large enough to cost the learner
the square root of the block length in expected loss. Only the
row coordinate $s=x_1/r\in[-1,1]$ matters. We choose
\[
 J=\min\{T,\max(1,\lfloor(P\sqrt T/r)^{2/3}\rfloor)\},\quad
 L=\lceil T/J\rceil,\quad b=\frac{1}{128\sqrt L}.
\]
Divide play into $J$ balanced consecutive blocks of lengths at most $L$.
In each block take a fresh fair sign $\theta$. With independent uniforms
$U_t$ on $[0,1]$ set
\[
 f_t=U_t+U_t(1-U_t)|s-\theta b|/4 .
\]
This is the channel of Section~\ref{sec:lower} with parameter at most
$1/2$. The fields are convex in the row. They have saddles
$(r\theta b e_1,0)$ of value $U_t$. For $J>1$ the path length is at
most $2rb(J-1)\le rJ^{3/2}/(64\sqrt T)\le P$, and for $J=1$ it
is zero. Every excess payment is nonnegative.

For the two signs the channel parameters differ by at most $b/2$.
The law up to the start of a block is common. By the chain rule,
the relative entropy between the two history laws before any decision
within the block, including the controller's tape, is at most
$54Lb^2/4<1/16$. Their total variation is at most $1/4$. Any sign
prediction thus has average error at least $3/8$. Predict from the
sign of $s$ to obtain $\EE|s-\theta b|\ge3b/8$. Since the conditional
mean excess is $|s-\theta b|/24$, each round costs at least $b/64$
in expectation. Now $L\le2T/J$, so the total is at least
$c_*\sqrt{TJ}$. Writing $u=(P\sqrt T/r)^{2/3}$, one has
$J\ge\frac12\min\{T,\max(1,u)\}$, whereas
$L_T(P,r)=\sqrt T(1+\sqrt u)$. This proves the lower bound.
All random fields may be drawn before play, so averaging gives the
deterministic oblivious claim.

\subsection{Small motion in the aggregate problem}

We now return to the value of the sum. A saddle path of length
at most $P$ gives a fixed pair of comparison actions even when
the players do not know $P$. Let $P_x$ and $P_y$ denote the
lengths of the two coordinate paths, with $P_x+P_y\le P$.
Translate the inball centers to zero. The polygonal row path lies
within distance $P_x/2$ of its arclength midpoint $x_0$, which
belongs to the body by convexity. Put
$\tau_x=P_x/(2r+P_x)$ and $x'=(1-\tau_x)x_0$. At every time,
\[
 x'=(1-\tau_x)x_t^*+\tau_x u_t,\qquad u_t\in rB,
\]
because $(1-\tau_x)P_x/2=\tau_x r$. If $P_x=0$, the comparison
is simply the common row coordinate. The column gives $y'$ and
$\tau_y$ in the same way. Convexity, concavity and the saddle
inequalities now give
\[
 f_t(x',y)\le v(f_t)+\tau_x,\qquad
 f_t(x,y')\ge v(f_t)-\tau_y .
\]
Thus $V_T-W_T^{\mathrm{st}}$ lies between $-T\tau_y$ and
$T\tau_x$. In particular a common saddle makes the benchmarks
equal. In general their distance is at most $TP/(2r+P)$.
For the two static policies, $S_T-W_T^{\mathrm{st}}$ lies
in the same interval enlarged at the two ends by the respective
positive static regrets. These comparisons are pathwise and
simultaneous, so no measurable choice of the midpoint is needed.
The length of the interval suffices to compare $S_T$ with $V_T$.
By concavity of $u/(2r+u)$ on the nonnegative half-line,
$\tau_x+\tau_y\le 2P/(4r+P)$. We obtain
\[
 \EE N_T\le C(D+1)^9\sqrt T\log(eT)+\frac{2TP}{4r+P}.
\]
Each player here uses the zero-budget policy, regardless of
the actual motion.

\subsection{A single saddle change can retain the aggregate rate}
\label{sec:switch}

With no motion the two benchmarks coincide. For any fixed positive
budget we can still force the aggregate rate, provided we modify
the continuation test. The linear continuation in
Section~\ref{sec:lower} can have a distant stage optimum. To
prove Corollary~\ref{cor:switch}, we add a quadratic centered at
the selected bump. Its gradient vanishes at the desired aggregate
saddle, while its curvature keeps the new stage saddle nearby.

In the simplex coordinates of Section~\ref{sec:probes}, each body
contains $B$ and lies in $RB$. We display fields $g$ in unscaled
units. The actual payment field is $(1+g/R^4)/2$, which divides
absolute errors by $2R^4$ and preserves all saddle pairs.
Set $n=\lfloor T/2\rfloor$,
padding with a zero field in unscaled units if needed.
Assume $n\ge1$ and $\alpha=\min\{1,P\}>0$. Put $m=(D+6)/2$ and
let $\ell=1$ in the oblivious case and $\ell=\log(en)$ in the
adaptive case. The parameters are
\[
 \eta_0=2^{-36}(\ell/n)^{1/m},\qquad
 \eta=\alpha^4\eta_0,\qquad a_0=64\alpha\sqrt{\eta_0}.
\]
In the joint ball of radius $\alpha/16$ about $(\alpha e_1/2,0)$ take a
maximal $2a_0$-separated set of centers $z_i=(x_i,y_i)$, $1\le i\le M$. By
covering the ball,
\begin{equation}\label{eq:switchpack}
 M\ge(\alpha/(32a_0))^D=(2^{-11}/\sqrt{\eta_0})^D.
\end{equation}
The balls of radius $a_0$ have disjoint interiors and lie within
distance $\alpha/8$ of $(\alpha e_1/2,0)$. Put
\[
 b(x,y)=\tfrac1{32}\|x\|^2(2R^2-\|y\|^2),\qquad
 \phi_i(z)=(1-\|z-z_i\|^2/a_0^2)_+^3 .
\]
Let the signs $\theta_i$ be independent and fair, and let the
$U_t$ be independent uniforms on $[-1,1]$, independent of the
signs. For the first $n$ rounds the field is
\begin{equation}\label{eq:early}
 b(z)+\frac14\left[U_t+\eta(1-U_t^2)\sum_i\theta_i\phi_i(z)\right].
\end{equation}
The functions are twice continuously differentiable. Inside a support the Hessian of the unit-scale bump is
$-6(1-\|u\|^2)^2 I+24(1-\|u\|^2)uu^\top$,
with norm at most 30, and both derivatives through order two vanish at its
edge. The perturbation Hessian norm is at most $30\alpha^2/(4\cdot64^2)$. The
base has $x$-curvature at least $2R^2/32$ and negative $y$-curvature of
magnitude at least $2(3\alpha/8)^2/32$ on the supports. These dominate the
perturbation, and elsewhere the signs of the curvatures hold directly. Thus
\eqref{eq:early} is a bounded convex--concave game after scaling. In fact
$b\le R^4/16$, and the scalar in brackets is in $[-1,1]$ by monotonicity in
$U_t$. Removing $U_t/4$, the payoff is zero at $x=0$ and nonnegative
everywhere, at least $\alpha^2/512$ on all the open supports.

Let $N$ count first-block queries in the open supports. The
adversary can decide before play whether to append zeros, since
the expected count depends only on the known policy and prefix
law. If $\mathbb E N\ge n\eta_0$, appending zero games leaves
the aggregate saddle at $(0,0)$. The common scalar cancels, and
the visits alone cost at least $\alpha^2 n\eta_0/512\ge n\eta/512$
in expectation in unscaled units.

Suppose then that $\mathbb E N<n\eta_0$. How much information
about the signs can these visits carry? At a query in support
$i$, subtracting $b$ in unscaled units and multiplying by four
gives the monotone transform
\[
 U+\theta_i e(1-U^2),\qquad 0\le e=\eta\phi_i(z)\le\eta .
\]
For either sign the derivative bounds the density on $[-1,1]$
between $1/[2(1+2\eta)]$ and $1/[2(1-2\eta)]$. The likelihood
ratio differs from one by at most $8\eta$. For densities $p,q$, write ${\mathrm{KL}}(p,q)=\int
p\log(p/q)$. By $\log u\le u-1$, this is at most $\int q(p/q-1)^2$,
hence at most $64\eta^2$ here, in either order.

The likelihood calculation in Section~\ref{sec:posterior} applies
with the zero-perturbation law as reference. Given the transcript
$\mathcal H$ of prefix actions and payments, the signs are
independent and the controller's tape is independent of them.
Let $L_i$ be the posterior log odds of sign $+1$ versus $-1$
in support $i$. Given the true signs, the conditional expected
signed log ratio at a hit is the corresponding relative entropy.
Using $\mathbb E[\theta_i\mid\mathcal H]=\tanh(L_i/2)$ and
$u\tanh(u/2)\ge |u|-1$ as in the argument following
\eqref{eq:signed} gives
\begin{equation}\label{eq:odds}
 \mathbb E\sum_i |L_i|\le M+64\eta^2\mathbb E N
                          \le M+64 n\eta_0^3.
\end{equation}
From \eqref{eq:switchpack}, $n\eta_0^3/M\le2^{11D-36m}\ell$. Also $\log
M\ge7D\log 2$ and in the adaptive case $\log M\ge\ell/8$. For the latter, set
$u=\log n$ and use $\log(1+u)\le1+u/2$ and $D/(4m)\ge1/8$.

The continuation must make one sign decisive for the aggregate
value while keeping the stage saddle within the motion budget.
For a selected $i$, the adversary repeats the field
\begin{equation}\label{eq:late}
 \ell_i(z)=-\langle\nabla b(z_i),z\rangle+\frac{R^2}{8}(\|x-x_i\|^2-\|y-y_i\|^2)
\end{equation}
for the last $n$ rounds, in the same units. The range bound follows for
example from $\|\nabla_x b\|\le4R^3/32,\ \|\nabla_y b\|\le2R^3/32$. The
additional quadratic has magnitude at most $R^2(R+1)^2/8$. It keeps the
second block's own saddle close to 0. That saddle is
\[
 (x_i+4\nabla_x b(z_i)/R^2,\ y_i-4\nabla_y b(z_i)/R^2).
\]
Its coordinate norms are at most $3\|x_i\|/2\le27\alpha/32$ and
$5\|y_i\|/4\le5\alpha/64$, so it is feasible. The inverse affine maps have
linear parts of norm at most $1/2$ since the rounded bodies contain unit
balls and the originals have diameter at most one. Thus the change from the
first block saddle $(0,0)$ has total original length at most $\alpha$.
The aggregate has a saddle at $z_i$, since the gradient there vanishes
including the bump terms, and the two slices are convex and concave. Its
unscaled value is exactly
\begin{equation}\label{eq:switchvalue}
 n[b(z_i)+\ell_i(z_i)]+\tfrac14\sum_{t\le n} U_t
       +\tfrac\eta4\,\theta_i\sum_{t\le n}(1-U_t^2).
\end{equation}
Replacing the two sums in \eqref{eq:switchvalue} by $0$ and $2n/3$ costs at most
$\sqrt n$ in expected absolute error. Indeed, a simultaneous bound
for all indices is
\[
 \tfrac14\Big|\sum_{t\le n} U_t\Big|+
 \tfrac{\eta}{4}\Big|\sum_{t\le n}(1-U_t^2-2/3)\Big| .
\]
We use unconditional second moments here, even when restricting
the error to a selection event. Given the transcript and the
selected index, the terminal payment depends only on these data
and the controller's tape. Both selection rules below use only
the transcript, the signs and independent adversary coins. Thus
conditional on successful selection, its index and the transcript,
the tape remains independent of the selected sign.

For a given index the two proxy values $v_0\pm n\eta/6$ differ
by $n\eta/3$, where $v_0$ is the first term in
\eqref{eq:switchvalue}. By the triangle inequality, the conditional
mean absolute error relative to the proxy is at least this
separation times the smaller conditional sign probability.
We subtract the cost of replacing the actual value by its proxy
only after averaging. The two adversaries differ in how they
keep the smaller sign probability large.

For the oblivious test the index is uniform and independent,
drawn in advance. Averaging \eqref{eq:odds} over this choice
gives $\mathbb E|L_i|\le2$ for the random index. With probability
at least $1/2$ its absolute log odds are at most four, so the
smaller posterior probability is at least $1/(1+e^4)$. This
gives expected error $\Omega(n\eta)-\sqrt n$.

For the adaptive test \eqref{eq:odds} and the bounds following it
give $\mathbb E\sum_i |L_i|\le M\log M/8$. By Markov's inequality,
with probability at least $1/2$ at least half the indices have
$|L_i|\le(\log M)/2$. With so many uncertain signs the adversary
can afford to reject some indices to make the selected sign fair.
For each index let $p_i=1/(1+\exp |L_i|)$. Given the signs and
transcript, independently
accept each index with probability one for the less probable sign
and $p_i/(1-p_i)$ for the more probable sign, breaking ties in
a fixed way. The first accepted index determines the continuation
\eqref{eq:late}. If none is accepted, the adversary appends zeros.

Conditional on the transcript the two signs each contribute mass
$p_i$ to acceptance at index $i$. The acceptance probabilities are
therefore $2p_i$, independently across indices. On the indicated
event the probability of no acceptance
is at most $\exp(-M/(1+\sqrt M))$. Earlier rejections involve only
other signs and independent coins. The selected sign is therefore
fair even given the successful index and transcript. This yields
$\Omega(n\eta)-\sqrt n$ again, now with $\ell=\log(en)$.

For short horizons or small budgets the subtracted error may
be too large. We also have a common-saddle example of order
$\sqrt T/R$ in actual payment units. In the one-block experiment
of Section~\ref{sec:blocks} take $s=x_1/R$ in simplex coordinates
and $b=1/(128R\sqrt T)$. Both minimizers are feasible
since $B$ is included, and the information bound only decreases.
This covers $T=1$. For $T\ge2$ the larger of this bound and
$(c_* n\eta-\sqrt n)/(2R^4)$ is at least a numerical constant times
$n\eta/R^4$, by splitting at $c_*n\eta=2\sqrt n$. Since
$1/m=2/(D+6)$ and $R=2(D+1)^2$, this proves the two claimed
rates. Any padded zero or stop rounds can keep the preceding saddle.
All adversary coins may be fixed by averaging, leaving at most one
change of saddle on every realization. When $P=0$ the asserted
one-change lower bounds vanish.

The fourth power of $\alpha$ comes from using the same quadratic
curvature across the whole domain even when the saddles are close.
We can reduce the dependence to the second power of $\alpha$ by
keeping the quadratic only where the proof needs it. For
$0<\alpha\le1$ let
\[
 J_\alpha(u)=
 \begin{cases}
 \|u\|^2/\alpha,&\|u\|\le\alpha,\\
 2\|u\|-\alpha,&\|u\|>\alpha .
 \end{cases}
\]
Replace every squared norm in $b$ and \eqref{eq:late} by
$J_\alpha$ of the same argument, using the new $b$ also in the
linear term. The bump profiles and radii are unchanged, but their
height parameter becomes $\eta=\alpha^2\eta_0$. The function
$J_\alpha$ is convex and continuously differentiable, with gradient
norm at most two.
On either body $0\le J_\alpha\le2R$, so $2R^2-J_\alpha\ge R^2$.
The new base is convex--concave, bounded by $R^3/8$, with gradient
norms at most $R^2/8$ and $R/8$. The absolute value of the new
suffix is at most $(R^3+R^2)/8+R^2(R+1)/4<R^4$.

On the supports both coordinates lie in the quadratic region.
The signed diagonal curvatures are at least $R^2/(16\alpha)$
and $\|x\|^2/(16\alpha^2)\ge9/1024$. Both exceed the perturbation
bound $30/(4\cdot64^2)$. The base there is at least
$9R^2\alpha/2048$, so each visit still costs at least
$\alpha^2/512$ after the perturbation. In the suffix the candidate
saddle displacements from $z_i$ are now
$4\alpha\nabla_x b(z_i)/R^2$ and $-4\alpha\nabla_y b(z_i)/R^2$.
Their lengths are at most $\|x_i\|/2$ and $\|y_i\|/4$,
respectively. Both displacements thus lie in the quadratic region,
which verifies stationarity and the same motion bound.
At $z_i$ the aggregate gradients still cancel.
The stop comparison uses $n\eta=\alpha^2 n\eta_0$, and
\eqref{eq:odds} uses only $\eta\le\eta_0$. Hence the rest of the
argument gives both lower estimates with $\alpha^2$ in place of
$\alpha^4$. This refinement uses the bounded convex--concave
class of Corollary~\ref{cor:switch}.

The row curvature is larger, so we can narrow the bumps in the
row directions and fit more of them into the same region. For
$n\ge1$ and $0<\alpha\le1$ we keep the base and suffix built from
$J_\alpha$. By exchanging the factors and complementing payments
we may take $p\ge q$, since this preserves both the absolute error
and the path length. Put
\[
 s_*=\max\{1,n\alpha^{5+p/2}\},\qquad
 \eta_0=2^{-36}(\ell_*/s_*)^{1/m},\qquad \eta=\alpha^2\eta_0,
\]
where $\ell_*=1$ for an oblivious choice and $\ell_*=\log(e s_*)$
for an adaptive one. In the same Euclidean region of centers
use the norm $(\|x\|^2/\alpha+\|y\|^2)^{1/2}$ for separation
and for the bump profiles. Each support lies in the Euclidean
ball of the new radius $a_0=64\alpha\sqrt{\eta_0}\le\alpha/4096$
about its center. The row Hessian bound for the perturbation
becomes $30/(4\cdot64^2\alpha)$, within the row margin above,
and the column bound is unchanged.
Balls in this norm have $\alpha^{p/2}$ times the Euclidean
volume at the same radius, so the covering argument now gives
\[
 M\ge\alpha^{-p/2}(2^{-11}/\sqrt{\eta_0})^D .
\]
The base estimate above in fact leaves at least $\alpha/512$
per visit. Stopping thus suffices when $\EE N\ge n\alpha\eta_0$.
Otherwise the excess over $M$ in \eqref{eq:odds} is at most
$64n\alpha^5\eta_0^3$, and
\[
 n\alpha^5\eta_0^3/M
 \le 2^{11D}s_* \eta_0^m=2^{11D-36m}\ell_* .
\]
The same bound $\log M\ge\ell_*/8$ follows with $s_*$ in place
of $n$. The two selection arguments and the common-saddle
comparison therefore give a lower bound
$c_*(D+1)^{-8} n\alpha^2(\ell_*/s_*)^{1/m}$.
Since $s_*\le n$ and $\log(e s)/s$ decreases for $s\ge1$,
this includes the quadratic dependence above.

\subsection{Private play with a single saddle change}\label{sec:privatemotion}

For private play we would like to reuse the coupling of
Section~\ref{sec:private}. The difficulty is that the virtual
column can change the minimizing row on every round. Adding
$|x|$ to the bilinear prefix makes zero a minimizing row for
every virtual column. The two continuations can then move the
row a prescribed distance in opposite directions.

In the affine coordinates $x,y\in[-1,1]$ of
Section~\ref{sec:private}, let $0\le a_0\le1$ and $c=1/(1+a_0)$.
The hidden fair sign $\sigma$ is independent of the tapes and
any advance public signal. With $n=\lfloor T/2\rfloor$ and
$m'=T-n$, the two experiments have the following payments.
\[
 \begin{array}{c|cc}
 & t\le n & t>n\\ \hline
 \mathrm{A} & c(|x|+xy)/2 & c|x-\sigma a_0|\\
 \mathrm{B} & c(|x|+xy_t')/2 & c|x-\sigma a_0| .
 \end{array}
\]
Here $y_t'$ is the virtual column computed from past payments.
All fields are convex--concave and lie in $[0,1]$. In both
experiments $(0,0)$ is a saddle throughout the prefix and
$(\sigma a_0,0)$ is a saddle throughout the suffix. The affine
row coordinate can be realized along a segment joining points
where it attains its extrema. The change therefore costs at most
$a_0/2$ under the diameter convention. For $T\ge2$ on a ball of
radius $r$ centered at zero, taking $x=u_1/r$ for a row point $u$
and placing the saddles on this diameter gives length $ra_0$.

Conditional on any advance public signal, the coupling gives
identical total payments. For $Y'=\sum_{t\le n}y_t'$, maximizing
the prefix sum over a fixed column gives $cn|x|$ in A and
$c(n|x|+xY')/2$ in B. Both functions are $cn$-Lipschitz in $x$.
Since $m'\ge n$, adding $cm'|x-\sigma a_0|$ makes $\sigma a_0$
a minimizer of each total, including at equality. Consequently
\[
 V_T^{\mathrm A}-V_T^{\mathrm B}
 =\frac{ca_0}{2}(n-\sigma Y').
\]
As the prefix is independent of the sign, one experiment has
expected absolute error at least $na_0/[4(1+a_0)]$. The same
averaging over the virtual tape as in Section~\ref{sec:private}
needs only past payments. The argument applies with
$a_0=\min\{1,2P\}$ on general bodies and $a_0=\min\{1,P/r\}$ on balls.

The displayed saddles give an upper bound on the shortest path
length. On balls we can prescribe that minimum exactly when
$T\ge2$ and $a_0>0$. Multiply the two bilinear terms $xy$ and
$xy_t'$ by a common $\kappa\in(0,1)$. Each prefix field now has
a unique minimizing row coordinate, zero, since its payment is
at least $c(1-\kappa)|x|/2$. The suffix requires coordinate
$\sigma a_0$, so every saddle path has length at least $ra_0$
and the displayed saddles attain it. Both prefix sums after
maximization remain $cn$-Lipschitz. The difference of the values
becomes $c\kappa a_0(n-\sigma Y')/2$. Letting $\kappa$ tend to
one recovers the same lower bound on the supremum.

On balls the one-block test in Section~\ref{sec:blocks} also
forces order $\sqrt T$ with no motion. Together with the static
upper bound above, this gives the following bounds on the
private aggregate minimax error $\mathcal E_T$ against
non-anticipating games on radius-$r$ balls with at most one
saddle change and motion at most $P$.
\[
 \begin{aligned}
 \mathcal E_T&\ge c_*\min\{T,\sqrt T+TP/r\},\\
 \mathcal E_T&\le\min\{T,C_*(D+1)^9\sqrt T\log(eT)+2TP/(4r+P)\}.
 \end{aligned}
\]
For $T\ge2$ the lower estimate follows by taking the larger of
the two tests and using $n\ge T/3$. The common-saddle test covers
$T=1$. Thus even players who agree on their policies in advance
must incur the linear motion term.

\section{Scope of the finite checks}\label{sec:verification}

The companion program \texttt{verify.py} checks individual steps
in the geometric and probabilistic arguments on finite examples.
The proofs in the text and appendices establish the continuum
geometry, concentration bounds, strategic quantifiers and
operation counts. The sharper dimension estimates, the policy
for an announced packing, the midpoint comparison, the modified
bump construction and the private one-change bound are analytic
refinements outside the finite checks. The formalization described
below concerns the numbered statements at their stated bounds.

The rational checks include both tilt budgets for $2\le D\le256$,
sample dyadic horizons, two contractions on an asymmetric body,
kernel moments and the entropy cancellation for two-point laws.
They follow the clipped potential for 2,048 steps of a separable
game and test coincident labels, a projection gap, the last-interval
inequality, quadtree lifetimes and the common-saddle testing balance.

For the adaptive lower bound the program evaluates densities at
rational observations on 32 histories with three bits and four
tapes. It checks the posterior factorization and conditional tape
law in Section~\ref{sec:posterior}. Independent distance comparisons
determine the first wrong bit for each true vector, including ties
and points on either side of a midpoint. The checks compare the
selected index and its conditional payment for illustrative
continuations. They concern individual histories and do not
integrate the error probability over transcripts.

Further examples cover the virtual column, an earlier three-block
simulation, equality in the two-sign tradeoff, the quadratic
comparison, exit measures, the two filtrations of
Lemma~\ref{lem:feedback}, saddle motion and payment rescaling.
Some logarithm, density and path-rounding checks use floating-point
arithmetic. The program does not run the full anytime policy.

\appendix
\section{A staggered quadtree on two-dimensional fibers}\label{sec:tree}

In two dimensions there is a simpler way to control interpolation.
For the crease in Section~\ref{sec:crease}, the sum of midpoint
defects on a square stays bounded as the grid is refined.
Monotonicity of the slice slopes extends this observation to every
Lipschitz convex--concave game on a square. On balls we discretize
all but one coordinate on each side, then build a quadtree on
each resulting pair of one-dimensional fibers.

\begin{proposition}\label{prop:tree}
On $B_p\times B_q$ a fixed-horizon quadtree policy with one payment
per round has
\[
 \EE N_T=O_D\big(T^{(D+1)/(D+2)}\log^{1+4/(D+2)}(eT)\big).
\]
Its time exponent exceeds $\rho$ by $(D-2)/((D+2)(D+6))$.
\end{proposition}

For $D=2$ the quadtree recovers the time exponent $3/4$.
In higher dimensions the loss in Proposition~\ref{prop:tree}
comes from enumerating the other coordinates.

\subsection{A finite comparison game}

Let $h=2^{-j}$, $j\ge3$. In the first $d-1$ coordinates of either ball,
the base points form a lattice of mesh $h/D$ restricted to the open
unit ball. For $d=1$ there is just the empty coordinate. Rounding each
coordinate toward zero gives error at most $h$ and never increases the
norm. In the exceptional case of rounding to the sphere, moving a nonzero
coordinate one mesh toward zero adds at most $h$. Above each base point
$u$ the last coordinate is $\sqrt{1-|u|^2}\,s$, with comparison list
$s\in[-1+h,1-h]$ on $2/h$ equal subintervals including endpoints. The
new fiber before trimming is at least as long as the old one. Trimming
and taking a nearest list point cost at most $2h$ in the last coordinate,
so the list is a $4h$-net.
Counting lattice points gives at most $P_0=(3D/h)^{D-2}$ fiber pairs
and $n_d\le(3D/h)^d$ pure actions on a side of dimension $d$.

For any row action $x$, a net point within $4h$
of $(1-4h)x$ is $(1-4h)x+4h b$ with $|b|\le1$. Convexity increases
the per-round row cost by at most $4h$ against all opposing actions.
The column case follows by negation. Let $C_t$ be the table of
cumulative payoffs on these lists and let $W_t$ be its mixed value.
At the barycenter of an optimal row mixture, Jensen's inequality
bounds every listed column payoff by $W_t$. Approximating the remaining
columns gives $V_t\le W_t+4hT$. At the barycenter of an optimal
column mixture the analogous row estimate and weak duality give
$V_t\ge W_t-4hT$.

To control the slopes near the ends of a fiber, we divide each
half of the normalized fiber into strips according to the distance
to the nearer endpoint. The distance ranges over the intervals
$[2^i h,2^{i+1}h]$, $0\le i<j$. Each strip is at most as long
as the available distance on either side. After rescaling the
strip to $[0,1]$, the outer secants of a bounded convex slice
bound its slopes between $-1$ and $1$. Negating a concave slice
gives the same bound. Each of the resulting $4j^2 P_0$ or fewer
unit squares has its own quadtree down to depth $j$.

\subsection{Interpolation over a leaf's lifetime}

When a leaf splits, a child cannot inherit all the information
it needs from the parent. For example, the convex functions
$|u|$ and $u^2$ agree at $-1,0,1$ but differ by $1/4$ at $1/2$.
Even exact measurements at the parent's three points leave the
child's midpoint value on a past round undetermined.

Each leaf therefore records sums only over its own active
lifetime. It has eight labels, one for each corner and edge
midpoint. The horizontal defect is the endpoint average minus
the midpoint value, and the vertical defect reverses the sign.
All four defects are nonnegative. Bilinear interpolation of the
lifetime sum from the corners errs by at most twice the largest
defect. Indeed, the chord error of
a convex slice is nonnegative and concave. Interpolation to the
farther endpoint bounds it by twice its central value. Convexity
first bounds the interior value by interpolation along the two
vertical sides, whose excesses above their chords satisfy this
bound. Concavity gives the other inequality from the horizontal
sides.

After a round, a nonterminal leaf splits if any estimated
defect exceeds $8hT$. Its lifetime then ends, its corner estimates
freeze, and four children start at zero on the next round. To
estimate a comparison entry, the controller adds the interpolants
along its path through the frozen nodes and the active leaf,
assigning edges deterministically. Each round appears exactly
once on that path.

If every lifetime label error is at most $hT$ at every prefix,
a split has true defect greater than $6hT$. The preceding test
and the one-round bound limit each nonterminal defect to
$10hT+1$, including the last round of a lifetime.
The error at such a node is at most $2(10hT+1)+hT$, including the
error in its corner estimates. At depth $j$, separate Lipschitz bounds
give interpolation error at most $2hT$. Thus for $hT\ge1$ the cumulative
table and its value have error at most
\begin{equation}\label{eq:tree-error}
  E=24(j+1)hT.
\end{equation}

To count splits, fix a level with side $s=2^{-i}$. For one
field, the horizontal midpoint defects along a full line sum
to at most $s/2$. Indeed, each defect is $s/4$ times the
difference between adjacent half-edge slopes, and the slopes
increase monotonically in $[-1,1]$. There are $1+1/s$ lines
and each edge occurs at most twice. Negation gives the vertical
bound. Thus the total per square per level per round is at most
$4$, and nonnegativity gives the same bound for any active
subset. At most $1/h$ splits per level per square can occur
on the accuracy event. An integer cap for labels, also dominating each
pure action count since $\max(p,q)\le D-1$, is
\[
  M=\left\lceil 32j^2P_0(1+4j/h)+(3D/h)^{D-1}\right\rceil.
\]
There are at most $L_0=64j^2P_0\,4^j$ potential node labels over all
trees, including inactive ones, by summing the geometric series.

\subsection{One observation per round}

The cap $M$ must accommodate both the lifetime labels and the
actions of the player learning against a frozen mixture. We
choose the confidence parameter $w$ and restrict the mesh by
\begin{equation}\label{eq:tree-budget}
  w=\lceil\log_2(64(T+1)^5(L_0+2M+4))\rceil,\qquad
  Th^3\ge 32 M w.
\end{equation}
One draw assigns the round to measurement, cost estimation or
exploitation with respective probabilities $h,h,1-2h$. On a
measurement round the controller selects an active label uniformly
and plays its point. It credits that label with the payment
multiplied by the number of active labels divided by $h$. Every
other label, including every inactive one, has zero increment.

If a split would exceed the cap, the controller stops measuring
and uses arbitrary plays. We retain the measurement that triggered
the attempted overflow and set subsequent increments to zero.
Thus the decision to record a payment is predictable.

The mixed value of the estimated table determines the mode as in
Section~\ref{sec:play}. At the start of a high interval after prefix
$l$, the controller freezes an optimal maximizing mixture $v$ for that
table. Exploitation draws the row from the current weights and the
column independently from $v$. The cost estimation
draw samples a uniform row and a column from $v$, crediting that row
with the payment times $n_p/h$. In low mode a minimizing row mixture $u$
is frozen, the columns learn, and their costs are one minus the payment,
scaled by $n_q/h$ on cost estimation rounds. Cost estimates are zero on other
rounds. Weights start uniform at each reset and are multiplied by
$\exp(-\gamma c_i)$ on estimated costs $c_i$, with $\gamma=h^2/M$.
Finite optimal mixtures have measurable choices, for instance enumeration
of linear program bases with deterministic tie breaking.

Conditional on the field and past, the estimates are unbiased
for each lifetime label, each pure action cost within its mode
(zero outside it) and the predictable weighted average of costs.
Nonnegativity, the range bound and conditional means at most one
give \eqref{eq:tail} with $H=T$ and $B'=M/h$ for the centered
increments. The actual payment about its conditional mean obeys
the same bound. By \eqref{eq:tree-budget} a union bound gives
prefix errors at most $hT$ except with probability at most
$(T+1)^{-2}$. On the accuracy event the split count applies
even to the first split that would exceed the cap, ruling out
such a split. Duplicate points have distinct labels.

On any mode interval the estimated weighted cost is at most $T+2hT$.
Comparing the log total weight with the best individual log weight,
using $e^{-x}\le1-x+x^2/2$ for $x\ge0$ and $c_i^2\le (M/h)c_i$,
bounds estimated regret by
\[
  \frac{\log n_d}{\gamma}
  +\frac{\gamma M}{2h}(T+2hT)\le 2hT .
\]
The two interval comparisons with true costs add at most $4hT$,
including the comparison with the best action chosen in hindsight.
Actual payments differ from total exploitation means by at most
$4hT$ on the interval, including both types of exploration.
On a high interval $(l,r]$ we have
$\min_i(C_lv)_i\ge W_l-2E$ by \eqref{eq:tree-error}, so
\[
  W_r\ge\min_i(C_rv)_i
  \ge W_l-2E+\min_i((C_r-C_l)v)_i .
\]
Thus the payment increment exceeds the benchmark increment by
at most $L=2E+10hT$. In low mode $\max_i(u^\top C_l)_i\le W_l+2E$
and $W_r$ is at most the corresponding terminal maximum, giving
the reverse bound. On a last high interval the preceding low
decision bounds the initial excess by $E+1$, and the last decision
bounds the shortfall by $E+1$. Initialization costs zero and a
low interval reverses the signs. Including the net approximation
gives $N_T\le3E+1+14hT$ on the accuracy event and $N_T\le T$
on its complement.

The label count gives $M=O_D(j^3 h^{1-D})$, and the confidence
parameter satisfies $w=O_D(\log(eT))$. Substituting these estimates
into \eqref{eq:tree-budget}, we find that the finest feasible
dyadic mesh has width $h=O_D((\log^4(eT)/T)^{1/(D+2)})$.
For the bounded initial range in which no mesh is feasible, we
use the trivial bound. Combining these estimates with
\eqref{eq:tree-error} proves Proposition~\ref{prop:tree}.

\subsection{Why isotropic refinement loses the exponent}

For the crease in Section~\ref{sec:crease}, the dyadic interval
of side $s=2^{-i}$ containing $1/3$ has fractional offset $1/3$
or $2/3$. Substitution gives the stated defect $s/12$. Starting
each child at zero still leaves many cells to refine. If the
game repeats and measurements are exact, a cell that meets the
crease splits after $\lfloor96hT\,2^i\rfloor+1$ active rounds at
threshold $8hT$.
For $h=2^{-m}$, $T=2^{3m}$ and $m\ge10$, the sum of these lifetimes
on a path through depth $m-9$ is at most
\[
  192T/512+m<T.
\]
Thus the isotropic rule creates at least a constant times $h^{1-D}$
labels for fixed $D$.

The level count persists across normalized fibers. Put the crease
in the last row coordinate and average its location uniformly over
$[1/4,3/8]$. For row bases of norm at most $1/4$, the fiber
half-length lies in $[\sqrt{15}/4,1]$. The normalized crease
then lies in $[1/4,1/2]$, a subinterval of the strip $[0,1/2]$.
At every sufficiently fine level the probability that its offset
falls in the middle half of a dyadic interval is bounded below.
A positive fraction of bases satisfy the norm restriction, so
averaging gives locations with a large level count even after
normalization. The lifetime calculation above concerns the
isotropic cube rule. Neither count implies that the cells can
carry independently variable payoffs.

\section{Boundary covers for the finite-horizon minimax bound}
\label{sec:quadratic}

The quadtree covers all action pairs. For a known horizon the
finite minimax argument of Section~\ref{sec:conditioning} lets
us work instead with a predicted game. If the cumulative values
of the predicted and realized games differ substantially, a
single pair of actions and a choice of order witness the gap.
This is all we need to encode in Lemma~\ref{lem:feedback}.
To obtain the smaller dimension factor stated after
Theorem~\ref{thm:main}, we count the possible supporting slopes
together with the locations at which they can occur.

We use the simplex normalization and constants of
Section~\ref{sec:probes}. On the normalized bodies take
$0<\delta\le1/8$ and write
\[
 X=(1-\delta)K_1,\quad Y=(1-\delta)K_2,\quad Z=X\times Y,\qquad
 \bar z=(1-\delta)z
\]
with a bar also applied to one coordinate. Since the balls of radius
$\delta$ about the separate coordinates fit in the original bodies, each
game bounded in absolute value by one is $2/\delta$-Lipschitz on $Z$ in
either variable. The contraction argument of Section~\ref{sec:inward}
costs at most $2\delta T$ for sums.

\subsection{Turning a discrepancy into a regularized value gap}

For a known game $g$ on $Z$ and an alternative $h$, define
\[
 d(h,g)=\max_{(x,y)\in Z}
  \max\{h(\bar x,y)-g(x,\bar y),\,g(\bar x,y)-h(x,\bar y)\}.
\]
To see why these two comparisons suffice, take two sums $F,G$.
Let $x$ be a minimizing saddle coordinate of $G$ and $y$ a
maximizing saddle coordinate of $F$. The inward shifts preserve
feasibility, so $F(\bar x,y)\ge v_Z(F)$ and $G(x,\bar y)\le v_Z(G)$.
Interchanging the sums gives $|v_Z(F)-v_Z(G)|\le d(F,G)$.

\begin{lemma}\label{lem:reg}
For each continuous convex--concave $g$ with $|g|\le1$ there is
a list of probability laws on $Z$, of size
\begin{equation}\label{eq:count}
 N\le A^D\delta^{-D/2},\qquad A=10^9R^2
\end{equation}
such that every continuous convex--concave $h$ with $|h|\le1$ satisfies
\begin{equation}\label{eq:probe}
 d(h,g)\ge16\delta\ \Longrightarrow
 \max_{\mu\ \text{on list}}\int |h-g|\,d\mu\ge d(h,g)/C_1 .
\end{equation}
\end{lemma}

\begin{proof}
Adding the same quadratic to both games can turn a discrepancy
at one pair into a gap between their values. At a saddle of the
regularized known game, Lemma~\ref{lem:drop} detects the gap on
one of two slices. The difficulty is that the quadratic we would
like to add depends on the other game. We must choose a short
list in advance that works for every $h$.

Write $d=d(h,g)\ge16\delta$. Let $F,G$ be the order of $h,g$
and $z=(x,y)$ a pair attaining $d=F(\bar x,y)-G(x,\bar y)$.
Put $\xi=\bar z$. The two supporting slopes we need are
\[
 w_1\in\partial_x F(\bar x,y),\qquad
 w_2\in\partial_y(-G)(x,\bar y),\qquad w=(w_1,w_2).
\]
Each factor $C=X,Y$ contains $\tfrac12 B$, so $\xi_i+\tfrac\delta2 B\subset
C$. Boundedness and the supporting inequalities imply
\begin{equation}\label{eq:support}
 \|w_i\|\le4/\delta,\qquad
 \max_{u\in C}\langle w_i,u-\xi_i\rangle\le2.
\end{equation}
Let $L$ be the least dyadic power $1,2,4,\ldots$ at least
$\max(1,\|w_1\|,\|w_2\|)$. Then $L\le 8/\delta$ and
\begin{equation}\label{eq:radial}
 \langle w,z\rangle\ge L/4-6.
\end{equation}
Indeed $\langle w_i,\xi_i\rangle\ge\|w_i\|/2-2$. For $L>1$ some norm exceeds
$L/2$. Divide by $1-\delta$, and for $L=1$ just use $-4/(1-\delta)$.

For a positive definite block diagonal matrix $M$ and center $a\in\mathbb R^D$ use
\[
 Q(x,y)=\tfrac12\|x-a_1\|_{M_1}^2-\tfrac12\|y-a_2\|_{M_2}^2,\qquad
 \|b\|_M^2=b^\top M b.
\]
The center may lie outside $Z$. Using fixed $y$ for the lower value of $F+Q$,
and fixed $x$ for the upper value of $G+Q$, gives
\begin{equation}\label{eq:square}
 \begin{aligned}
 v_Z(F+Q)-v_Z(G+Q)
 &\ge d+\delta\langle w,z\rangle\\
 &\quad-\tfrac12\|M^{1/2}(z-a)+M^{-1/2}w\|^2 .
 \end{aligned}
\end{equation}
To verify this, support the first slice at $\bar x$ and the
negated second slice at $\bar y$. Minimizing the affine lower
bounds plus their positive quadratics over the whole spaces and
subtracting the quadratics at $z$ gives
$\langle w,a-\xi\rangle-\|w\|_{M^{-1}}^2/2-\|z-a\|_M^2/2$.
Completing the square yields \eqref{eq:square}. The distinction
between the two points matters here. We take the slopes at the
shifted coordinates, but the square uses $z$.
Since $z=\xi+\delta z$, the subtracted cost is at most
\[
 \delta^2\|z\|_M^2+\|M^{1/2}(\xi-a)+M^{-1/2}w\|^2
\]
by $\|a'+b'\|^2\le 2\|a'\|^2+2\|b'\|^2$.

For each $L$ take scales $s=2^j\delta$ with $j\ge0$ and $sL\le8$.
Put $\chi=(256R^2)^{-1}$. We seek a list of matrices and centers with
\begin{equation}\label{eq:fit}
 \|M\|_{\mathrm{op}}\le\chi L^2,\qquad
 \|M^{1/2}(\xi-a)+M^{-1/2}w\|\le\sqrt{sL}/4.
\end{equation}
We first check why a matching entry for each $\xi,w$ satisfying
\eqref{eq:support} at that $L$ suffices. Since $\|z\|^2\le2R^2$,
the two costs in the upper bound for the square in
\eqref{eq:square} are at most $\delta L/16$ and $sL/16$, using
$\delta L\le8$. If $d<\delta L$ we set $s=\delta$. Otherwise
we take $s$ to be the largest listed scale with $sL\le d$.
Then $sL\ge d/2$ and $sL\le\max(d,\delta L)$. By
\eqref{eq:radial}--\eqref{eq:fit} the regularized value gap is at least
\begin{equation}\label{eq:gap}
 d+\delta L/4-6\delta-\delta L/16-sL/16
 \ \ge\ d/2+\delta L/8\ \ge\ sL/16.
\end{equation}

For every entry let $(x_0,y_0)$ be a saddle of $g+Q$.
In view of \eqref{eq:gap}, we apply Lemma~\ref{lem:drop} with
$H=sL/(16B_0)$ to both known convex slices
\[
 (g+Q)(\,\cdot\,,y_0),\qquad -(g+Q)(x_0,\,\cdot\,).
\]
Holding the other coordinate fixed embeds each law in $Z$.
If $v_Z(h+Q)$ is at least $sL/16$ below $v_Z(g+Q)$, then
$\min_x(h+Q)(x,y_0)\le v_Z(h+Q)$ gives that drop for the first
slice. In the other direction
$\max_y(h+Q)(x_0,y)\ge v_Z(h+Q)$ gives the drop for the negated
second slice. The common quadratic cancels in the observed
difference. Since $H\ge d/(32B_0)$, this proves \eqref{eq:probe}
once we construct and count the entries.

For small slopes a Euclidean net suffices. If $L=1$, take
$M=\chi I$ and cover $M^{1/2}\xi+M^{-1/2}w$ by a net of mesh
$\sqrt{s}/4$ in a ball of radius $40R$, using each net point
as $M^{1/2}a$.

A large slope must point nearly along a boundary normal.
For $L>1$ the list includes both possibilities for a block
with $k=\|w_i\|>L/2$. In that block let $b$ denote its dimension,
$C$ its domain, and $u=w_i/k$. By \eqref{eq:support},
\[
 \max_{p\in C}\langle u,p-\xi_i\rangle\le4/L.
\]
The point and the normal can be located with a single net on
the parallel body. A net of mesh $\varepsilon=L^{-1/2}$ on
$\partial(C+B)$ needs at most $(40R)^b \varepsilon^{1-b}$ points.
Indeed the balls of radius $\varepsilon/2$ at separated points
are disjoint in volume and lie in the shell between
$(1\pm\varepsilon/2)(C+B)$, since $C+B$ contains $B$. Dividing
the shell volume, at most
$b\varepsilon(3/2)^{b-1}(R+1)^b\operatorname{vol}(B)$, by the
volume of a small ball gives the claim, also for $b=1$.

By the support bound, the ray $\xi_i+t u$ exits $C+B$ at a last
feasible $t\in[1,1+4/L]$. A net point within $\varepsilon$ of
this endpoint has the form $p+n$, where $p$ is its nearest
point in $C$ and $\|n\|=1$. Indeed, $C+B$ is the closed
distance-one neighborhood, and every point at distance strictly
less than one is interior. Squared distance along segments gives
$\langle n,\xi_i-p\rangle\le0$. Thus
\begin{equation}\label{eq:normal}
 \begin{aligned}
 \|\xi_i+u-p-n\|&\le5/\sqrt L,\\
 \|\xi_i-p\|^2+\|u-n\|^2&\le33/L,\qquad
 |\langle n,\xi_i-p\rangle|\le21/L .
 \end{aligned}
\end{equation}
For the second inequality the cross term before doubling is at least $-4/L$.
For the third, replace $n$ by $u$ and use the product bound $33/(2L)$ on the
error.

For each such net point use
\[
 M_i=\chi\big[L(I-nn^\top)+L^2nn^\top\big],\qquad
 M_{3-i}=\chi L I.
\]
In block $i$, \eqref{eq:normal} puts
$M_i^{1/2}(\xi_i-p)+M_i^{-1/2}w_i$
in the ball of radius $200R$. The position contributes at most
$\sqrt{\chi}(6+21)$, the tangential part of $w_i$ at most $6/\sqrt{\chi}$
after scaling, and the normal part at most $1/\sqrt{\chi}$. In the other
block the uncentered scaled target has norm at most $17R\sqrt L$.
The product of two nets of mesh $\sqrt{sL}/8$ therefore gives
\eqref{eq:fit} after adding $M_i^{1/2}p$ back in the first block
to specify $M^{1/2}a$.

The number of entries per choice of block and scales is at most
\[
 \begin{aligned}
 &(40R)^b L^{(b-1)/2}
 \left(\frac{4000R}{\sqrt{sL}}\right)^b
 \left(\frac{4000R}{\sqrt s}\right)^{D-b}\\
 &\qquad\le (160000 R^2)^D s^{-D/2}L^{-1/2}.
 \end{aligned}
\]
This also dominates the count for $L=1$. The geometric sums cost
at most $2$ over $s/\delta$ and $4$ over $L$, since $D\ge2$.
Including the two block choices and the two slices proves
\eqref{eq:count}. The saving from locating the point and normal
together is the factor $L^{-1/2}$. It makes the sum over slopes
finite even without a slope bound at the original boundary.
\end{proof}

\subsection{Playing against a prior}

We can now use the same payments to track the predicted value
and to test the prediction. A maximal $\delta^2/8$-separated set
$S\subset Z$ gives the finite action net. The learner bins
payments with error at most $\delta$. By the slice Lipschitz
bound, rounding a point to $S$ changes any game or conditional
mean by at most $\delta$. After pushing all probe laws forward
by this rounding, \eqref{eq:probe} gives a law satisfying
\begin{equation}\label{eq:discr}
 d(h,g)\le 16\delta+C_1\left(2\delta+\int|h-g|\,d\mu\right) .
\end{equation}
For small $d$ any law suffices. The quadratics enter only in the
design of the laws, so we pay for rounding the original bounded
games alone.

Under each finite prior the controller recursively computes
$g_t$ and $G_t=\sum_{s\le t}g_s,\ G_0=0$ from the history. With
probability $1-\delta$ it rounds and plays a point satisfying
\[
 g_t(x,y)=v_Z(G_t)-v_Z(G_{t-1}).
\]
To see that such a point exists before rounding, observe that
monotonicity and translation by constants put the increment between
the minimum and maximum of $g_t$. Continuity along a segment fills
that interval. With probability $\delta$ the controller chooses
uniformly from the list of Lemma~\ref{lem:reg} for $g_t$ and
samples the chosen rounded law. This defines $q_t$ without using
$I$. Rounding costs at most $\delta$ per round and exploration at
most $2\delta$. By telescoping and \eqref{eq:paymean},
\begin{equation}\label{eq:track}
 \mathbb E|S_T-v_Z(G_T)|\le5\delta T+\sqrt T .
\end{equation}

It remains to compare the predicted value in \eqref{eq:track}
with the realized one. Let $F=\sum_t f_t$. The terminal index $I$
records a maximizing sign and point of $S$ in the two expressions
defining $d(F,G_T)$ restricted to $S$, with fixed tie breaking.
Rounding this witness, including the shifts, costs at most
$2\delta T$. Thus
\begin{equation}\label{eq:priori}
 \mathbb E|v_Z(F)-v_Z(G_T)|
 \le 2\delta T+\mathbb E\sum_t d(h_{t,I},g_t).
\end{equation}
For a fixed index the selected expression is a sum of linear
evaluations. We take conditional expectations one term at a time
given $\mathcal H_{t-1},I$. This proves \eqref{eq:priori} without
requiring the conditional games to sum to the realized aggregate
on each path.

For each fixed $t,i$ the law witnessing \eqref{eq:discr} serves
as the test in \eqref{eq:feedback}. Each law has weight at least
$\delta/N$ under $q_t$, so \eqref{eq:count} allows
$B_*=A^D\delta^{-D/2-1}$. There are at most two choices per net
point, giving
\[
 M_0\le 2(1+32R/\delta^2)^D.
\]
If $(\log M_0)\cdot A^D\le T\delta^{D/2+3}$, then
\eqref{eq:feedback} with $\lambda=\delta/(4B_*)$ bounds its
left side by $12\delta T$. Combining \eqref{eq:discr},
\eqref{eq:track} and \eqref{eq:priori} with the full-domain
comparison gives $(25+14C_1)\delta T+\sqrt T$.

The power in this budget is the same as in \eqref{eq:budget}.
With $m=(D+6)/2$ we choose
\begin{equation}\label{eq:chosenwidth}
 \delta=\left(\frac{100 D A^D\log(eAT)}{T}\right)^{1/m}.
\end{equation}
If the width in \eqref{eq:chosenwidth} exceeds $1/8$, then
$2T\le16\delta T$. Otherwise $\delta\ge T^{-1/m}$, so that
$\log M_0\le\log 2+D\log(1+32R\,T^{2/m})\le100D\log(eAT)$.
Thus the preceding budget holds. We have $A^{D/m}\le A^2$,
$A=O((D+1)^4)$, $C_1=O((D+1)^8)$ and
$\log(eAT)\le(1+\log A)\log(eT)$. Since $m=(D+6)/2$, the factor
$[100D(1+\log A)]^{1/m}$ is uniformly bounded. This gives
$C_*(D+1)^{16}R_T$, already within the stated dimension factor.
The finite minimax argument of Section~\ref{sec:conditioning}
removes the prior.

As in the path argument, we can save a further factor of $C_1$
by recording payments more precisely. With bin error
$\epsilon=\delta/C_1$ and mesh $\epsilon\delta/8$, the two
rounding errors inside the parentheses in \eqref{eq:discr}
total at most $2\epsilon$.
The witness count is at most $2(1+32RC_1/\delta^2)^D$.
Taking $\lambda=\delta/(4C_1 B_*)$ in \eqref{eq:feedback}
bounds its left side by $12\epsilon T$ provided
$C_1^2 A^D\log M_0\le T\delta^m$. This holds with numerator
$100D C_1^2 A^D\log(eAC_1 T)$ in \eqref{eq:chosenwidth}, by
the same net estimate. The total cost is then at most
$39\delta T+\sqrt T$, with the trivial bound if $\delta>1/8$.
Since $[100D C_1^2(1+\log(AC_1))]^{1/m}$ is uniformly bounded,
the resulting cost is at most $C_*(D+1)^8 R_T$. Neither
precision choice gives an operation count for the finite minimax
policy.

\section*{Formalization}

The accompanying Lean~4 archive
\texttt{minimax-\allowbreak nonsmooth-\allowbreak absolute-\allowbreak nash-\allowbreak value-\allowbreak regret-\allowbreak lean4-\allowbreak v201.tar.gz}
formalizes the nine numbered results of this manuscript
(Theorems~\ref{thm:main}--\ref{thm:dynamic},
Corollary~\ref{cor:switch}, Lemmas~\ref{lem:volume}--\ref{lem:reg},
and Proposition~\ref{prop:tree}) in the namespace \texttt{Nash},
using Lean~4.35.0 and Mathlib.
In Theorem~\ref{thm:main}, the polynomial real-arithmetic operation
bound is formalized in the first-order execution model
\texttt{Nash.Online.Lattice.Prog} together with the supplied charts,
frames, and membership predicates.
The file \texttt{SCOPE.md} inside the archive maps each numbered
statement to its Lean declarations, notes where the formal proofs take
an alternative route (such as avoiding determinant-based bases and
optional simplices), and documents the verification boundary for the
remaining intermediate or variant claim groups as well as the
separate finite checks in \texttt{verify.py}. Verification instructions
for unpacking and running the archived proof checks are provided in
the accompanying \texttt{README.md}.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}